\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=151mm,textheight=235mm,centering,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{24,65,97}
\usepackage[colorlinks,allcolors=ink,pdftitle={Small indices and conjugacy classes in fusion categories}]{hyperref}
\usepackage{bookmark}
\hypersetup{bookmarksdepth=2,linktoc=all}
\hypersetup{pdfauthor={Sebastian Burciu and S\'ebastien Palcoux}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\C}{\mathcal C}
\newcommand{\K}{\mathcal K}
\newcommand{\M}{\mathcal M}
\newcommand{\E}{\mathcal E}
\newcommand{\D}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\overline{\mathbb Z}}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\op}{\mathrm{op}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\coev}{\mathrm{coev}}
\newcommand{\FP}{\operatorname{FPdim}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Vect}{\mathrm{Vec}}
\newcommand{\tens}{\otimes}
\newcommand{\bo}{\boxtimes}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}

\newcommand{\A}{\mathcal A}
\newcommand{\N}{\mathcal N}
\newcommand{\B}{\mathcal B}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\lin}{\mathrm{lin}}
\newcommand{\SU}{\mathrm{SU}(2)}
\title[Small indices and conjugacy classes]{Small indices and conjugacy classes\\ in fusion categories}
\author{Sebastian Burciu}
\address[S. Burciu]{Institute of Mathematics ``Simion Stoilow'' of the Romanian Academy,
P.O. Box 1-764, RO-014700 Bucharest, Romania}
\email{sebastian.burciu@imar.ro}
\author{S\'ebastien Palcoux}
\address[S. Palcoux]{Beijing Institute of Mathematical Sciences and Applications,\newline
Huairou District, Beijing 101408, China}
\email{sebastien.palcoux@gmail.com}
\dedicatory{GPT-6.3 Astra assisted with the research and preparation of this manuscript.\\
Complete human verification is pending.}

\subjclass[2020]{Primary 18M20. Secondary 46L37, 16T05}
\keywords{Fusion category, conjugacy class, Jones index, Frobenius--Perron dimension,
coset, Drinfeld center, Fibonacci fusion rules, near-group fusion rules}
\begin{document}
\begin{abstract}
We determine the possible Frobenius--Perron dimensions of conjugacy
classes below four in complex fusion categories. They are the discrete
Jones indices $q_n=4\cos^2(\pi/n)$, $n\ge3$. The proof uses a Galois
action on classes that preserves multiplicities and conjugates normalized
sizes. For the ratio of the Frobenius--Perron dimension of the category
to a Galois conjugate, only odd parameters and $n=12$ occur strictly
between one and four. For odd $n\ge5$ the ratio $q_n$ forces a tensor
factor with the fusion rules of the even part of $\SU_{n-2}$.
The least ratio above four is $(5+\sqrt{21})/2$. It precludes a
braiding and forces a unique fusion subcategory with the near-group
rules $C_3+3$. This subcategory need not be a tensor factor.
We give field criteria for these ratios to occur in a fixed category.
A class of size strictly between two and three exists precisely when the category has a Fibonacci tensor
factor. We count these classes without assuming a braiding.

In a braided category we express each class size as a normalized
coset mass in the Drinfeld center. For classes of size below four we
determine the fusion rules generated by the underlying object and
count the classes for each odd $n\ge5$. The Jones restriction also
holds for components of restricted module categories, double cosets
and inclusions of connected Frobenius algebras. We determine the
seven possible Frobenius--Perron indices of fusion subcategories
through five.
\end{abstract}
\maketitle
\markboth{S. Burciu and S. Palcoux}{Small indices and conjugacy classes}
\begingroup
\linespread{1.10}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}
In the representation category of a finite group, the dimensions of
the conjugacy classes are the ordinary class sizes. In a nondegenerate
braided fusion category they are the squares of the Frobenius--Perron
dimensions of the simple objects. Which numbers can occur as class
sizes? What part of the tensor structure is determined by one small class?

Throughout, fusion categories are over $\CC$. We work with finite
semisimple left module categories, except where semisimplicity is
to be proved.
Write $\cZ(\C)$ for the Drinfeld center, $F:\cZ(\C)\to\C$ for the
forgetful functor and $I$ for its right adjoint. A \emph{conjugacy class}
of $\C$ is an isomorphism class of simple summands $Z$ of $I(\one)$.
We use Shimizu's terminology \cite[Definition~6.7]{ShChar} with
Frobenius--Perron dimension as the size, allowing arbitrary multiplicities.
Write $d_Z=\FP(Z)$ and $m_Z=[I(\one):Z]$.
We denote global dimension by $\dim(\C)$ and the ring of algebraic
integers by $\OO$. Put
\[
          \Delta=\FP(\C),\qquad q_n=4\cos^2(\pi/n)\quad(n\ge3).
\]
The numbers $q_n$ form the discrete part of Jones' index theorem
\cite{Jones}. The restriction to these numbers below four persists
without unitarity, a braiding or a pivotal structure.

\begin{theorem}\label{thm:gal}
For every complex fusion category $\C$ there is an action of
$\operatorname{Gal}(\overline{\QQ}/\QQ)$ on its distinct conjugacy classes
such that
\[
       m_{\sigma_*Z}=m_Z,\qquad
       \frac{d_{\sigma_*Z}}{\Delta}
          =\sigma\!\left(\frac{d_Z}{\Delta}\right).
\]
Every conjugate of $d_Z$ belongs to $(0,d_Z]$. In particular,
if $d_Z<4$ then $d_Z=q_n$ for some $n\ge3$. Every such value occurs
in a modular fusion category.
\end{theorem}

The first four sizes are $1,2,(3+\sqrt5)/2,3$. The first irrational
one detects a tensor factor. By Fibonacci fusion rules we mean the
rules on two simples $\one,T$ with $T^2\simeq\one\oplus T$.
This convention includes the Yang--Lee category.

\begin{theorem}\label{thm:fib}
A complex fusion category $\C$ has a conjugacy class $Z$ with
$2<d_Z<3$ if and only if it is tensor equivalent to
$\mathcal F\bo\D$, where $\mathcal F$ has Fibonacci fusion rules
and $\D$ is a fusion category. For every such $Z$ one has
\[
             d_Z=q_5,\qquad F(Z)\simeq\one\oplus T ,
\]
where $T$ generates a factor of this kind.
\end{theorem}

Each distinct Fibonacci tensor factor inside $\C$ accounts for exactly
$|U(\C)_{\rm ab}|$ such classes, where $U(\C)_{\rm ab}$ is the
abelianization of the universal grading group
(Corollary~\ref{cor:fib-count}).

\subsection{The Galois orbit of the unit}
The class $\sigma_*\one$ has multiplicity one and size
$\rho_\sigma=\Delta/\sigma(\Delta)$ by Theorem~\ref{thm:gal}.
This size is at least one since the underlying object contains the unit.
It is an algebraic integer, and the product of its successive
$\sigma$-translates around the finite orbit of $\Delta$ is one.
Thus it is a unit, excluding $2$ and $3$. The first two possibilities
above one are therefore $q_5$ and $q_7$. For $\sigma(\Delta)\ne\Delta$
this gives the sharp bound
\begin{equation}\label{eq:sharp-gap}
             \frac{\sigma(\Delta)}{\Delta}\le
                     \frac{3-\sqrt5}{2}.
\end{equation}
Equality forces a Fibonacci tensor factor by Theorem~\ref{thm:fib}.
For a Fibonacci category the two conjugates are $(5\pm\sqrt5)/2$,
so equality occurs. If \eqref{eq:sharp-gap} is strict, the sharp
bound is $1/q_7$, attained by $\SU_5$. Equality at this second
bound also forces a tensor factor.

The distinguished role of $\Delta$ is essential. Two distinct
smaller conjugates can be arbitrarily close in ratio. For example,
in $\SU_{p-2}$, with $p\ge7$ prime, the conjugates indexed by
$(p-1)/2$ and $(p-3)/2$ have ratio tending to one by the sine
formula in Section~\ref{sec:galois}.

Let $R_n$ be the based ring of the even labels in the unitary
Verlinde category $\SU_{n-2}$. Write $\langle V\rangle$ for the
fusion subcategory generated by the simple constituents of $V$.

\begin{samepage}
\begin{theorem}\label{thm:ratios}
As $\C$ and $\sigma$ vary, the possible values of $\rho_\sigma$
strictly between one and four are exactly
\[
            \{q_n:n\ge5\text{ odd}\}\ \cup\ \{q_{12}\}.
\]
Put $\K=\langle F(\sigma_*\one)\rangle$.
For $\rho_\sigma=q_n$ with $n\ge5$ odd, $\K$ is a tensor factor
with based ring $R_n$. For $\rho_\sigma=q_{12}=2+\sqrt3$,
$\K$ has the fusion rules of the $E_6$ even part.
As $\C$ ranges over braided fusion categories, the spectrum in
this interval is exactly $\{q_n:n\ge5\text{ odd}\}$.

In the interval $(4,1+q_{14}]$ the only possible ratio is
\begin{equation}\label{eq:gap}
             \rho_\sigma=\frac{5+\sqrt{21}}2 .
\end{equation}
It occurs in the Izumi--Xu category. Whenever \eqref{eq:gap} holds,
$F(\sigma_*\one)\simeq\one\oplus Y$ for a self-dual simple $Y$.
The simples of $\K$ are $\one,g,g^2,Y$, with the near-group rules
\begin{equation}\label{eq:ring}
          g^3=\one,\qquad gY=Yg=Y,\qquad
          Y^2=\one+g+g^2+3Y .
\end{equation}
The subcategory $\K$ need not be a tensor factor.
No braided fusion category has a ratio in $(4,1+q_{14}]$.
\end{theorem}
\end{samepage}

The proof uses the whole fusion matrix of $F(\sigma_*\one)$.
Its eigenvalues are the positive algebraic units $f_E/\sigma(f_E)$,
where $f_E$ ranges over the formal codegrees. This restricts the
graph of the matrix. To exclude the last exceptional path we show
how the matrix calculation behaves under restriction to a fusion
subcategory (Proposition~\ref{prop:galois-matrix}).

In $(4,1+q_{14}]$ we use the arithmetic classification of
\cite[Proposition~4.1]{FI}. Its upper endpoint is
$1+q_{14}=3+2\cos(\pi/7)$ in our notation. Only one of the thirteen
candidates is a unit. On the generated subcategory $\K$, the fusion
matrix of $F(\sigma_*\one)$ then differs from the identity by a matrix
of rank two. This determines \eqref{eq:ring}. A graded extension of
the Izumi--Xu category shows that $\K$ need not split off
(Example~\ref{ex:ix-extension}).

Corollaries~\ref{cor:field-test} and~\ref{cor:field-above-four}
test which of these ratios occur using $\Delta$ alone. For instance, the first bound
\eqref{eq:sharp-gap} is attained precisely when
$\sqrt5\notin\QQ(2\Delta/(5+\sqrt5))$. In that case $\C$ has
a unique Fibonacci subcategory and it splits off as a tensor factor.

\subsection{Classes in a braided category}
For braided categories we can determine the fusion rules generated
by every class of size below four, including classes outside the
Galois orbit of the unit.

\begin{theorem}\label{thm:graph}
Suppose $\C$ is braided and $d_Z=q_n<4$. Put $\K=\langle F(Z)\rangle$.
Then $K_0(\K)\simeq R_n$ as based rings, with one further possibility
$\ZZ[C_3]$ when $n=6$.
\begin{enumerate}
\item If $n\ge5$ is odd, $\K$ is a nondegenerate braided factor of
$\C$. Conversely, every such factor with based ring $R_n$ gives a
class of size $q_n$. More precisely, if $r_n$ is the number of fusion
subcategories of $\C$ with based ring $R_n$, there are exactly
$r_n|U(\C)|$ classes of this size, where $U(\C)$ is the universal
grading group.
\item If $n\ge8$ is even, the M\"uger center of $\K$ has rank two.
\end{enumerate}
\end{theorem}

The classification concerns fusion rules. It allows distinct
associators and braidings. For example, at size three both possibilities
occur already for symmetric categories, from the transpositions
of $S_3$ and the double transpositions of $A_4$.

\subsection{Class sizes as indices}
Suppose $\C$ is braided. Let $\C^+\subseteq\cZ(\C)$ be the image
of the embedding defined by the braiding. For a full subcategory
$\mathcal P$ closed under finite sums and summands we
write $\FP(\mathcal P)$ for the sum of the squares of the ambient
Frobenius--Perron dimensions of its distinct simples. The right
coset $\C^+Z$ consists of all summands of $U Z$ for $U\in\C^+$.
Theorem~\ref{thm:class-index} gives
\[
        Z\longmapsto\C^+Z,\qquad
        d_Z=\frac{\FP(\C^+Z)}{\FP(\C)} .
\]
The map is a bijection from conjugacy classes to right $\C^+$-cosets
in $\cZ(\C)$. This also follows from the decomposition of Liu and Zhu
\cite[Theorem~3.4 and Proposition~4.4]{LZ}. We give a direct proof by
counting components. The resulting branching formula gives both the
index identity and a rooted bipartite graph of norm $\sqrt{d_Z}$.
Below four the root position and the M\"uger center of $\K$ leave
only paths and $D_4$. Cosets of the M\"uger center of $\C$ itself
describe the classes detected by its braiding, which can form a
proper subset of all classes.

To explain the appearance of a Jones index, let $\E\subseteq\C$ be
any fusion subcategory, with no braiding assumed. Restrict an
indecomposable $\C$-module category $\N$ to $\E$ and choose an
indecomposable component $\mathcal P$. Inducing the inclusion back to
$\C$ gives a simple module functor $F_{\mathcal P}$. We prove
\[
 \frac{\sum_{J\in\Irr\mathcal P}\FP_\N(J)^2}{\FP(\E)}
       =\FP(F_{\mathcal P}F_{\mathcal P}^*),\qquad
 \frac{\sum_{J\in\Irr\mathcal P}|J|^2_\N}{\dim(\E)}
       =|F_{\mathcal P}|^2 .
\]
Here $|J|^2_\N$ is the squared norm defined by two traces in the
linking category. The first index is the square of the norm of a
bipartite graph. The second can differ from it. When the first is
at most four, the two are Galois conjugate. The same holds for sums
over components when the sum of the first indices is at most four.

In the regular module, removing the unit coset reduces the index
by one. Combining this observation with the $d$-number property
gives the following complete list for $\FP(\C)/\FP(\E)\le5$
\[
           1,\quad 2,\quad 3,\quad (5+\sqrt5)/2,\quad
           4,\quad 3+\sqrt3,\quad 5 .
\]
For inclusions of connected Frobenius algebras every $q_n$ occurs.
As the ambient unitary fusion category varies, these algebra indices
are precisely the indices of finite-depth irreducible subfactors.
How far does this agreement persist without unitarity? In our
companion paper \cite[Theorem~1.1]{FI} we prove that the two sets
still agree through $1+q_{14}=3+2\cos(\pi/7)$. The five indices
above four in this range give the five candidates for braided class
sizes in Corollary~\ref{cor:class-above-four}.

\subsection{Organization and relation to earlier work}
Sections~\ref{sec:blocks} and~\ref{sec:restrict} give the block
calculations and the index formulas. Sections~\ref{sec:double}--\ref{sec:algebra-index}
treat double cosets, small subcategory indices and Frobenius algebras.
Readers interested primarily in conjugacy classes can proceed
directly to Sections~\ref{sec:galois} and~\ref{sec:fibonacci},
which use only Lemma~\ref{lem:kronecker} from the preceding sections.
Section~\ref{sec:galois} constructs the action of Theorem~\ref{thm:gal}
and determines the fusion matrices for the small ratios.
Section~\ref{sec:fibonacci} uses the half-braiding of one class to
split off a tensor factor, proving Theorem~\ref{thm:fib} and
completing Theorem~\ref{thm:ratios}. It ends with the field criteria
of Corollaries~\ref{cor:field-test} and~\ref{cor:field-above-four}
and Example~\ref{ex:ix-extension}.
Sections~\ref{sec:classes} and~\ref{sec:graph} prove the class
correspondence and Theorem~\ref{thm:graph}. Corollary~\ref{cor:class-above-four}
gives necessary conditions on braided class sizes just above four. Section~\ref{sec:bounds}
applies the results to ranks.

Sections~\ref{sec:blocks}--\ref{sec:algebra-index} develop the
restriction and index results of the joint paper of Burciu, Palcoux
and Shen \cite[\S\S9--10 and 12]{BPS}. The application to class sizes
grew out of Burciu's observation that the right $\C^+$-cosets yield
the class sizes by normalization. Only Section~\ref{sec:application}
uses the Frobenius divisibility theorem of \cite{BPS}. Numbered
references to works with an arXiv link use the preprint numbering.

\section{Dimensions in a multifusion category}\label{sec:blocks}
We will attach a simple module functor $F$ to each component of a
restriction. Its two indices are $\FP(FF^*)$ and $|F|^2$. The first
uses a dimension in the fusion category of endofunctors of the source.
The second is a product of two traces, one at each end of $F$. We
describe the conventions for both calculations and prove the comparison
results we will need. For the block constructions see also
\cite[\S9]{BPS}.

\subsection{Blocks and internal Homs}
Write $UV$ for $U\tens V$, suppressing associativity and unit constraints.
In a complex multifusion category $\A$, decompose the unit as
$\one=\bigoplus_i\one_i$ and write $\A_{ij}=\one_i\A\one_j$ for the
corresponding blocks. Products of objects in
$\A_{ij}$ and $\A_{jk}$ belong to $\A_{ik}$, and duality interchanges
$\A_{ij}$ with $\A_{ji}$.

Fix a nonzero block $\A_{ij}$. The diagonal blocks $\C=\A_{ii}$ and
$\C'=\A_{jj}$ are fusion categories. The left $\C$-module $\A_{ij}$
is indecomposable. Indeed, for any two simples $J,K$ of the block,
$J^*J$ contains $\one_j$ and hence $K$ is a summand of $(KJ^*)J$.

For an indecomposable finite semisimple left $\C$-module category $\N$,
write $u_J=\FP_\N(J)$ for the positive module dimension. We use the
normalization of \cite[\S2.2]{WGT},
\[
       u_{UJ}=\FP(U)u_J,\qquad
       \sum_{J\in\Irr\N}u_J^2=\FP(\C).
\]
These conditions determine the additive function $u$ uniquely
\cite[Proposition 8.7]{ENO}. The internal Hom $[J,K]$ and the internal
endomorphism algebra $H_J$ are specified by
\[
 \Hom_\C(U,[J,K])\simeq\Hom_\N(UJ,K),\qquad
 H_J=[J,J]=\underline{\End}_\C(J),
\]
where multiplication is induced by composition. In this normalization
\cite[\S2.5, (2)]{ENOh} gives
\begin{equation}\label{eq:internal-dim}
                \FP([J,K])=u_Ju_K\qquad(J,K\in\N).
\end{equation}
To see how the normalization enters, fix $J$ and put $h(K)=\FP([J,K])$.
Rigidity gives $[J,UK]\simeq U[J,K]$, so $h+u$ is strictly positive on
simples and satisfies the same eigenvector equations as $u$. Thus
$h=c\,u$ for some scalar $c$. The multiplicity of a simple $U$ in $[J,K]$
is the multiplicity of the simple $K$ in $UJ$. Summing over $K$ yields
\[
 c\,\FP(\C)=\sum_{K\in\Irr\N} h(K)u_K
           =\sum_{U\in\Irr\C}\FP(U)u_{UJ}
           =\FP(\C)u_J ,
\]
as required.

We will frequently use cyclic symmetry across two blocks. For arbitrary
$J\in\A_{ij}$ and $K\in\A_{ji}$ we have
\begin{equation}\label{eq:cyclic-block}
                     \FP_\C(JK)=\FP_{\C'}(KJ).
\end{equation}
Indeed, on the real Grothendieck spaces in the simple bases, left
multiplication by $J$ and $K$ defines matrices
\[
 L_J:K_0(\A_{ji})_{\mathbb R}\longrightarrow K_0(\C)_{\mathbb R},
 \qquad
 L_K:K_0(\C)_{\mathbb R}\longrightarrow K_0(\A_{ji})_{\mathbb R}.
\]
The matrix $L_JL_K$ acts by $JK$ on the regular module of $\C$,
and $L_KL_J$ acts by $KJ$ on the $\C'$-module $\A_{ji}$. In each
case the dimension vector is a strictly positive left eigenvector,
so the corresponding eigenvalue is the spectral radius. The two
products have the same nonzero spectrum, proving \eqref{eq:cyclic-block}.

For $J,L\in\A_{ij}$ rigidity identifies $[J,L]$ with $LJ^*$.
Applying \eqref{eq:internal-dim} in the two opposite blocks gives
\begin{equation}\label{eq:two-ends}
       u_J^2=\FP_\C(JJ^*)=\FP_{\C'}(J^*J)=u_{J^*}^2 .
\end{equation}
Summing over $J\in\Irr\A_{ij}$ and using the bijection of simples
under duality shows that $\FP(\C)=\FP(\C')$.

\subsection{Squared norms on restricted supports}\label{sec:supports}
For $X\in\A_{ij}$ choose a left dual with maps
$\ev_X:X^*X\to\one_j$ and $\coev_X:\one_i\to XX^*$.
Given a comparison isomorphism $p_X:X\to X^{**}$, put
\[
 t_X(p_X)=\ev_{X^*}(p_X\tens1_{X^*})\coev_X,\qquad
 \tau_X=t_X(p_X),\qquad \tau'_X=t_{X^*}((p_X^{-1})^*).
\]
The first trace is taken at $\one_i$ and the second at $\one_j$.
We identify both endomorphism rings with $\CC$.
For simple $X$, such an isomorphism exists since $\one_i$ is a
summand of $XX^*$ and
$\Hom(XX^*,\one_i)\simeq\Hom(X,X^{**})$.
Each trace is nonzero by multiplicity one. Rescaling $p_X$ rescales
the two factors inversely, so the squared norm
$|X|^2=\tau_X\tau'_X$ is intrinsic \cite[\S2.4]{ENO}.

On a block unit we use its canonical comparison when evaluating
a duality map. On a product $XY$ of composable objects we take
$p_X\tens p_Y$ using the tensor structure of the double dual. The evaluation
and coevaluation of a product give
\[
            \tau_{XY}=\tau_X\tau_Y,\qquad
            \tau'_{XY}=\tau'_X\tau'_Y.
\]
We equip $X^*$ with $(p_X^{-1})^*$. This interchanges the two traces
since $t_{X^{**}}(p_X^{**})=t_X(p_X)$. Comparisons are attached to the
indicated expressions. Different occurrences of isomorphic objects
may therefore carry different comparisons. We use no pivotal structure.

Here is how these conventions apply to module categories. For a finite
list of indecomposable finite semisimple left $\C$-module categories
$\N_a$, form the linking category with blocks $\Fun_\C(\N_a,\N_b)$.
We compose functors in diagram order, so $FG$ means first $F$, then $G$
and the left dual $F^*$ is the right adjoint of $F$. This category is
multifusion by \cite[Theorems 2.15--2.16]{ENO}. For $\N_1=\C$ and
$\N_2=\N$, evaluation at the unit identifies the first diagonal block
with $\C$ and the $(1,2)$-block with $\N$. An object $J$ of $\N$
corresponds to the functor $U\mapsto UJ$. Write $|J|^2_\N$ for its
squared norm when $J$ is simple. Adding further module categories to
the list leaves the adjunctions and these scalars unchanged.

For a set $P$ of simple classes in a block put
$\mu(P)=\sum_{S\in P}|S|^2$. In particular
$\dim(\C)=\mu(\Irr\C)$ is the global dimension of $\C$.
By \cite[Proposition 2.17]{ENO}, applied to the indecomposable
summand containing $\one_i,\one_j$,
\begin{equation}\label{eq:blocksum}
                 \dim(\C)=\mu(\Irr\A_{ij})=\dim(\C').
\end{equation}
We need a version of this identity on parts of two blocks.

\begin{lemma}\label{lem:mass-support}
Let $J\in\A_{ij}$ be simple, $P\subseteq\Irr\A_{ik}$ and
$Q\subseteq\Irr\A_{jk}$. Write $JQ\subseteq P$ if every simple
constituent of $JT$ for $T\in Q$ belongs to $P$, and similarly for
$J^*P$. Then
\begin{equation}\label{eq:supports}
          JQ\subseteq P,\quad J^*P\subseteq Q
                     \quad\Longrightarrow\quad\mu(P)=\mu(Q).
\end{equation}
\end{lemma}
\begin{proof}
The point is to account for the action of the double dual on
multiplicity spaces. Choose comparisons on $J$ and on the simples in
$P$ and $Q$. For any two objects equipped with comparisons define
$B_{X,Y}$ on $\Hom(X,Y)$ by
\[
                    (B_{X,Y}f)^{**}=p_Y f p_X^{-1}.
\]
Full faithfulness of the double dual makes $B_{X,Y}$ a linear
automorphism. For an object $W$ decomposed as $\bigoplus_S S\tens V_S$,
where $V_S$ is a multiplicity space, write $p_W$ on each summand
as $p_S\tens A_S$. Here we use the corresponding decomposition of
$W^{**}$, with $V_S^{\vee\vee}$ identified with $V_S$.
By definition $B_{S,W}$ acts on $V_S$ as $A_S$ and $B_{W,S}$
acts on $V_S^\vee$ as $(A_S^{-1})^t$. The latter is precisely
the multiplicity matrix of the comparison on the dual summand.
Taking the two traces therefore gives
\begin{equation}\label{eq:two-trace-sums}
 \tau_W=\sum_S \tau_S\,\tr_{\lin}B_{S,W},\qquad
 \tau'_W=\sum_S \tau'_S\,\tr_{\lin}B_{W,S}.
\end{equation}

For $S\in P$ and $T\in Q$, set $M_{TS}=\tr_{\lin}B_{S,JT}$.
Under the rigidity isomorphism
\[
 \Hom(S,JT)\longrightarrow\Hom(J^*S,T),\qquad
 f\longmapsto(\ev_J\tens1_T)(1_{J^*}\tens f),
\]
the automorphism $B_{S,JT}$ corresponds to $B_{J^*S,T}$.
Indeed, with these product comparisons $B$ respects composition and
tensor products. It fixes the evaluation, since
$\ev_{J^{**}}((p_J^{-1})^*\tens p_J)=\ev_J$ under the double-dual
identifications. The same argument fixes the coevaluation.

The closure conditions allow us to apply the first formula of
\eqref{eq:two-trace-sums} to $JT$ and the second to $J^*S$ without
any terms outside $P$ and $Q$. Since $\tau'_{J^*}=\tau_J$, we obtain
\[
       \sum_{S\in P}M_{TS}\tau_S=\tau_J\tau_T,\qquad
       \sum_{T\in Q}M_{TS}\tau'_T=\tau_J\tau'_S.
\]
Contracting the first identity against $\tau'_T$ and the second
against $\tau_S$ gives
\[
 \tau_J\mu(Q)=\sum_{T\in Q,\,S\in P}\tau'_T M_{TS}\tau_S=\tau_J\mu(P).
\]
We can cancel $\tau_J$ because $J$ is simple.
\end{proof}

\subsection{Exchanging the two factors}\label{sec:exchange}
To apply results for fusion categories to an off-diagonal simple $J$,
we realize the pair $J,J^*$ as a single simple object of a fusion
category. The exchange of the two factors makes the product with
itself diagonal.

\begin{lemma}\label{lem:block-exchange}
Every simple $J\in\A_{ij}$ has $|J|^2\in\OO\setminus\{0\}$.
If $\C=\A_{ii}$ is pseudo-unitary, then $|J|^2=\FP_\C(JJ^*)$.
\end{lemma}
\begin{proof}
Let $\sigma$ exchange the two factors of $\A\bo\A$. Form the crossed
product by the group of order two with multiplication
$(U,g)(V,h)=(U\,g(V),gh)$. Let $\B$ be the corner
at $e=\one_i\bo\one_j$ in degree zero. It is closed under duality and
its unit is simple, so it is a fusion category. For $(U,g)$ to belong
to this corner we need $e\,U\,g(e)\simeq U$. Thus an odd coefficient
has left and right supports $e$ and $\sigma(e)$,
respectively, so the two components are
\[
           \B_0=\C\bo\C',\qquad \B_1=\A_{ij}\bo\A_{ji}.
\]
This holds also for $i=j$. The grading is faithful. The dimension
equalities for the diagonal blocks and
\cite[Proposition 2.21 and Corollary 4.28]{DGNO} give
$\dim(\B)=2\dim(\C)^2$ and $\FP(\B)=2\FP(\C)^2$.

For the odd simple $Y=(J\bo J^*,\sigma)$ we have
\begin{equation}\label{eq:Y}
                |Y|^2=(|J|^2)^2,\qquad \FP(Y)=u_J^2 .
\end{equation}
Indeed the dual of $(U,\sigma)$ is $(\sigma(U^*),\sigma)$ with
coevaluation $\coev_U$ and evaluation $\sigma(\ev_U)$. For a comparison
$v:U\to U^{**}$ the two traces are $t_U(v)$ and
$\sigma(t_{U^*}((v^{-1})^*))$. Transport from $\sigma(e)$ to $e$
preserves the latter scalar. The squared norm of $Y$ is therefore that
of its coefficient, giving the first identity by multiplicativity
under external products and duality invariance. For the second,
use \eqref{eq:two-ends} to compute
\[
      Y^2\simeq(JJ^*\bo J^*J,1),\qquad
      \FP(Y)^2=\FP_\C(JJ^*)\,\FP_{\C'}(J^*J)=u_J^4.
\]

The squared norm of $Y$ is an algebraic integer by
\cite[Remark 2.5]{ENO}. Hence so is $|J|^2$. If $\C$ is pseudo-unitary,
then so is $\B$ by the dimension formulas. Thus $|Y|^2=\FP(Y)^2$
by \cite[Proposition 8.23]{ENO}, so $|J|^2=\pm u_J^2$. The sums of
$|J|^2$ and $u_J^2$ over the block both equal $\FP(\C)$ by
\eqref{eq:blocksum} and normalization. All signs are positive, giving
\begin{equation}\label{eq:block-pu}
                  |J|^2=u_J^2=\FP_\C(JJ^*).
\end{equation}
\end{proof}

\subsection{Restriction to a smaller corner}\label{sec:local-theorem}
A subcategory containing $JJ^*$ is large enough to recover both
the mass of the component generated by $J$ and the individual
squared norms in that component.

\begin{lemma}\label{lem:admissible-corner}
Let $J\in\A_{ij}$ be simple and let $\E\subseteq\A_{ii}$ be a fusion
subcategory containing $JJ^*$. Denote by $\E J$ the full subcategory
of summands of $UJ$ for $U\in\E$. Then
\begin{equation}\label{eq:local-sum}
   \dim(\E)=\sum_{K\in\Irr(\E J)}|K|^2
           =\sum_{\substack{K\in\Irr\A_{ij}\\KJ^*\in\E}}|K|^2 .
\end{equation}
Each simple $K\in\E J$ has $|K|^2_{\E J}=|K|^2$, where the left side
uses the linking category over $\E$ and the right side uses $\A$.
In particular, if $\E$ is pseudo-unitary, $|J|^2=\FP(JJ^*)$.
\end{lemma}
\begin{proof}
The category $\E J$ is indecomposable over $\E$ since each of its
simples is connected to $J$ by the action.
A simple $K$ belongs to $\E J$ precisely when $KJ^*\in\E$. Indeed,
if $K$ is a summand of $UJ$ with $U\in\E$, then $KJ^*$ is a summand of
$UJJ^*\in\E$. Conversely $K$ is a summand of $(KJ^*)J$.
In Lemma~\ref{lem:mass-support} take
\[
       k=i,\qquad P=\Irr\E,\qquad Q=\{K^*:K\in\Irr(\E J)\}.
\]
The inclusion $JQ\subseteq P$ follows by dualizing $KJ^*\in\E$.
For $U\in\E$ the dual of $J^*U$ is isomorphic to $U^*J$,
giving $J^*P\subseteq Q$. Since duality preserves squared norms,
\eqref{eq:supports} gives \eqref{eq:local-sum}.

To compare individual terms, fix $K\in\Irr(\E J)$. For any $L\in\E J$
the object $LK^*$ lies in $\E$. Indeed, choosing $U,V\in\E$ with
$L$ a summand of $UJ$ and $K$ a summand of $VJ$, we see that $LK^*$
is a summand of $UJJ^*V^*$. Thus right tensoring defines two
$\E$-module functors
\[
 F:\E\longrightarrow\E J,\quad U\longmapsto UK,\qquad
 G:\E J\longrightarrow\E,\quad L\longmapsto LK^* .
\]
Use a comparison $K\simeq K^{**}$ to take $K^*$ as both duals,
and denote the resulting duality maps by
\[
 a:\one_i\to KK^*,\quad b:K^*K\to\one_j,\qquad
 c:\one_j\to K^*K,\quad d:KK^*\to\one_i .
\]
Tensoring on the right with $(a,b)$ gives the unit and counit of
$F\dashv G$, and $(c,d)$ gives those of $G\dashv F$. The two
trace composites on $U\in\E$ and $L\in\E J$ are $1_U\tens(da)$
and $1_L\tens(bc)$. The product of their scalars $(da)(bc)$ equals $|K|^2$
in $\A$, proving the claimed equality since $F$ represents $K$.

In particular, for $K=J$ the product $FG$ on $\E$ is right
tensoring with $JJ^*$. If $\E$ is pseudo-unitary, apply
Lemma~\ref{lem:block-exchange} to $F$ in this linking category to
obtain $|J|^2=\FP_\E(JJ^*)$.
\end{proof}

\section{Indices of restricted components}\label{sec:restrict}
Let $\N$ be an indecomposable finite semisimple left $\C$-module
category and $\E\subseteq\C$ a fusion subcategory. Restriction to
$\E$ can split $\N$ into several components. Each component has
intrinsic dimensions over $\E$ and inherits ambient dimensions from
$\N$. We first compare their Frobenius--Perron normalizations.
The corresponding comparison of squared norms will require induction.

\subsection{Restriction to one component}
Fix $J\in\Irr\N$. Denote by $\E J$ the full subcategory of summands of
$UJ$ with $U\in\E$. Write $u_K=\FP_\N(K)$, and let $(H_J)_\E$
be the sum of the isotypic components of $H_J=\underline{\End}_\C(J)$
belonging to $\E$. The ambient mass of $\E J$ is
\[
            L_\E(J)=\sum_{K\in\Irr(\E J)}u_K^2 .
\]

\begin{samepage}
\begin{proposition}\label{prop:restriction}
The subcategory $\E J$ is the indecomposable component containing
$J$ in the restriction to $\E$. For each simple $K$ of $\E J$,
\begin{equation}\label{eq:restriction}
     \frac{\FP_{\E J}(K)^2}{u_K^2}
       =\frac{\FP(\E)}{L_\E(J)}
       =\frac{\FP((H_J)_\E)}{\FP(H_J)}\le 1 .
\end{equation}
In particular the following conditions are equivalent.
\begin{enumerate}
\item $\langle H_J\rangle\subseteq\E$.
\item $\FP_{\E J}(J)=u_J$.
\item $L_\E(J)=\FP(\E)$.
\item $\FP_{\E J}(K)=u_K$ for every simple $K$ of $\E J$.
\end{enumerate}
\end{proposition}
\end{samepage}
\begin{proof}
The subcategory $\E J$ is stable under $\E$, and by construction all
its simples are connected to $J$ by the action. Its complement is
stable as well. Indeed, if $K\in\Irr(\E J)$ occurs in $UL$ for
$U\in\E$ and $L$ simple, then $L$ occurs in $U^*K$ by rigidity,
so $L\in\E J$. This proves the component assertion.

The restriction of $u$ to this component is a positive module
dimension function. Hence $\FP_{\E J}(K)=a\,u_K$ for a positive
constant $a$ independent of $K$. Taking the sum of squares gives
$\FP(\E)=a^2 L_\E(J)$, which proves the first equality.

For $U\in\E$ we have naturally
\[
 \Hom_{\E J}(UJ,J)\simeq\Hom_\C(U,H_J)
                   \simeq\Hom_\E(U,(H_J)_\E).
\]
Thus $\underline{\End}_\E(J)\simeq(H_J)_\E$. This is an isomorphism
of algebras, since the product on the isotypic part is closed by
tensor closure of $\E$ and represents the same composition maps. Apply
\eqref{eq:internal-dim} to $J$ before and after restriction, using
that the positive dimension character of $\C$ restricts to that of
$\E$. This gives the second equality. The unit occurs in $(H_J)_\E$,
and every nonzero complement has positive dimension. Thus the ratios
are positive and equal to one precisely when $H_J\in\E$.
\end{proof}

Thus $\langle H_J\rangle$ is the least fusion subcategory for which
restriction to the component of $J$ preserves its normalized dimension.
The last condition shows that every simple in this component retains its
dimension as well.

\subsection{Right cosets}
For the regular module category and a simple $X\in\C$ we have
$H_X=XX^*$ and $u_X=\FP(X)$.
Write $\D_X=\langle XX^*\rangle$.
With the terminology of \cite[\S2]{BB}, $\E X$ is a right coset,
with $\E$ acting on the left. Put
$\FP(\E X)=\sum_{Y\in\Irr(\E X)}\FP(Y)^2$, computed in $\C$.
For $Y\in\Irr(\E X)$, Proposition~\ref{prop:restriction} reads
\begin{align}
 \FP(\E X)&=\frac{\FP(\E)\FP(X)^2}{\FP((XX^*)_\E)}
                  \ \ge\ \FP(\E), \label{eq:coset}\\
 \FP_{\E X}(Y)&=\sqrt{\frac{\FP(\E)}{\FP(\E X)}}\,\FP(Y).
                  \label{eq:coset-ray}
\end{align}
The first formula also follows by comparing the coefficients of $[X]$
in \cite[Corollary 2.7]{BB} with the second subcategory trivial.
Equality in \eqref{eq:coset} holds precisely for $\E\supseteq\D_X$.
This explains why the order of $X$ and $X^*$ matters for right cosets.

\begin{example}\label{ex:direction}
The two subcategories $\D_X$ and
$\D_{X^*}=\langle X^*X\rangle$ can have the same dimension and give
different indices at $X$. Consider the cyclic permutation example
of \cite[Example 11.2]{BPS}. In $\Rep(S_3)^{\bo n}\rtimes C_n$, $n\ge2$,
let $s$ shift each factor to the next and let $V_i$ be the standard
two-dimensional representation in the $i$th factor. Put $X=(V_1,s)$,
where $(U,g)(W,h)=(U\,g(W),gh)$. The dual is
$X^*=(V_n,s^{-1})$, giving
$XX^*=(V_1^2,1)$ and $X^*X=(V_n^2,1)$. Since the square of the
standard representation contains all three simple representations,
$\D_X$ and $\D_{X^*}$ are the first and last factors, of dimension six.
Only the unit of $XX^*$ lies in the last factor. Thus
\[
 \FP(\D_X X)=6,\qquad \FP(\D_{X^*}X)=24.
\]
The normalized dimensions of $X$ in these components are $2$ and $1$,
respectively, by \eqref{eq:coset-ray}.
\end{example}

\subsection{Squared norms under restriction}\label{sec:component-norms}
Return to an arbitrary $\N$ and let $\mathcal P$ be one component
of $\N|_\E$. For a simple $K$ of $\mathcal P$ there are now two
squared norms, $|K|^2_\N$ computed over $\C$ and $|K|^2_{\mathcal P}$
computed over $\E$. We compare them by factoring the inclusion
through the induced category $\widetilde{\mathcal P}=\Ind_\E^\C\mathcal P$.
The first map in
\[
       \mathcal P\hookrightarrow
       \widetilde{\mathcal P}\xrightarrow{\ F_{\mathcal P}\ }\N
\]
preserves squared norms. The second multiplies the squared norms
of the simples in the image of $\mathcal P$ by a common factor.

\begin{proposition}\label{prop:component-norms}
The inclusion $\mathcal P\hookrightarrow\N$ induces a simple
$\C$-module functor $F_{\mathcal P}:\widetilde{\mathcal P}\to\N$,
where $\widetilde{\mathcal P}=\Ind_\E^\C\mathcal P$.
In the linking category of these two $\C$-modules we have
\begin{equation}\label{eq:component-norms}
  c_{\mathcal P}:=\frac{\sum_{L\in\Irr\mathcal P}|L|^2_\N}{\dim(\E)}
     = |F_{\mathcal P}|^2
     = \frac{|K|^2_\N}{|K|^2_{\mathcal P}}
     \in\OO\setminus\{0\}
     \qquad(K\in\Irr\mathcal P).
\end{equation}
The common factor divides each $|K|^2_\N$ in $\OO$.
The functor is an equivalence if and only if $H_J\in\E$ for one,
equivalently every, simple $J$ of $\mathcal P$.
\end{proposition}
\begin{proof}
\emph{Realization of the functor.}
Choose a simple $J\in\mathcal P$ and let
$A=\underline{\End}_\E(J)\simeq(H_J)_\E$. Since $J$ generates
$\mathcal P$ over $\E$, the reconstruction and induction results
of \cite[Theorem 2.1 and Lemma 2.2]{MM} identify
\[
    \mathcal P\simeq\E_A,\qquad
    \widetilde{\mathcal P}\simeq\C_A,
\]
where the subscript denotes right modules. The first equivalence
takes $J$ to $A_A$. The algebra $A$ is connected, since
$\Hom_\E(\one,A)\simeq\End_\N(J)=\CC$, and separable, since
$\E_A$ is semisimple \cite[Proposition 2.7]{DMNO}.
The bimodule splitting of multiplication is still a splitting in $\C$.
Hence $\C_A$ is semisimple and every module is a summand of a free
one. By free-module adjunction, $\End_{\C_A}(A)\simeq\Hom_\C(\one,A)$
is one-dimensional. Thus $A_A$ is a simple generator under the
$\C$-action, and $\C_A$ is indecomposable.

The evaluation $AJ\to J$ makes $J$ a left $A$-module object in $\N$.
The induced functor is
\[
             F=F_{\mathcal P}:\C_A\longrightarrow\N,\qquad
             V\longmapsto V\tens_A J.
\]
Indeed, on the full subcategory $\E_A\subseteq\C_A$ this formula
is the inverse of reconstruction followed by the original inclusion.
For $K\in\mathcal P$ denote the corresponding module in $\C_A$
by $\widetilde K$. Thus $F(\widetilde K)\simeq K$, and in particular
$F(A)\simeq J$. Evaluation at $A$ defines an injection
\[
            \End_{\Fun_\C(\C_A,\N)}(F)
                 \hookrightarrow\End_\N(J)=\CC.
\]
A module transformation is determined on free modules by its value
at $A$, hence also on all their summands. Semisimplicity of the
functor category \cite[Theorem 2.16]{ENO} now gives simplicity of $F$.

\emph{The embedded component.}
For a simple $K\in\mathcal P$ we claim that
\begin{equation}\label{eq:induced-end}
 \underline{\End}_{\C}(\widetilde K)\simeq\underline{\End}_\E(K)
                  \quad\text{as algebras in }\C .
\end{equation}
On objects $U\in\E$ the two representing properties agree by full
faithfulness of $\E_A\hookrightarrow\C_A$. For a simple $U$ outside
$\E$, write $W\in\E$ for the underlying object of $\widetilde K$.
There is no nonzero morphism $U\widetilde K\to\widetilde K$, since
even $\Hom_\C(UW,W)\simeq\Hom_\C(U,WW^*)$ vanishes. This proves
the claim, with multiplication preserved by the full embedding.

If $F$ is an equivalence, it identifies the left side of
\eqref{eq:induced-end} with $H_K$ for every simple $K\in\mathcal P$.
Conversely, if $H_J\in\E$ we have $A=H_J$, and $V\mapsto V\tens_A J$
is precisely the reconstruction equivalence for $\N$. We could
start with any simple $J\in\mathcal P$ since induction adjunction
characterizes $F$ up to isomorphism.

\emph{Comparison of traces.}
The embedded $\E_A$ is closed under summands and is the
$\E$-component of $\widetilde K$ in $\C_A$.
By \eqref{eq:induced-end} we may apply
Lemma~\ref{lem:admissible-corner} in the linking category over $\C$
to get
\[
          |\widetilde K|^2_{\widetilde{\mathcal P}}=|K|^2_{\mathcal P}.
\]
Now use the linking category for $\C,\widetilde{\mathcal P},\N$.
Under the identification of module objects with functors out of $\C$,
the product $\widetilde K F$ is simple and represents $K$, because
$F(U\widetilde K)\simeq U F(\widetilde K)\simeq UK$. Both traces
multiply for the product comparison. Consequently
\[
    |K|^2_\N=|\widetilde K|^2_{\widetilde{\mathcal P}}\,|F|^2
            =|K|^2_{\mathcal P}\,|F|^2.
\]
Summing over $K$ and applying \eqref{eq:blocksum} to $\mathcal P$
over $\E$ proves \eqref{eq:component-norms}. The two factors on the
right are nonzero algebraic integers by Lemma~\ref{lem:block-exchange},
giving the asserted divisibility.
\end{proof}

\subsection{Frobenius--Perron indices and the gap above one}\label{sec:coset-spectrum}
We isolate the arithmetic step common to the index and class-size
restrictions. Compare \cite[Remark 8.4]{ENO}.

\begin{lemma}\label{lem:kronecker}
Let $q$ be a positive real algebraic integer all of whose conjugates
lie in $[0,q]$. If $q<4$, then $q=q_n$ for some $n\ge3$.
\end{lemma}
\begin{proof}
A root $z$ of $t^2-(q-2)t+1$ is an algebraic integer.
For every embedding $\sigma$ the number $\sigma(q)-2$ belongs to
$[-2,2]$, so both roots of the conjugate quadratic have modulus one. By Kronecker's theorem
\cite[Lemma 3.3.14]{EGNO}, $z$ has finite order $n$, necessarily
at least three. Since $q=2+z+z^{-1}$ is the largest of its conjugates,
it equals $2+2\cos(2\pi/n)=q_n$.
\end{proof}

For a component $\mathcal P=\E J$, divide the ambient mass by
$\FP(\E)$ to obtain its normalized Frobenius--Perron mass. The
same functor that governs the change in squared norms also computes
this number.

\begin{theorem}\label{thm:component-gap}
Put $F=F_{\mathcal P}$. In the $\C$-module endofunctor category of
$\widetilde{\mathcal P}$ one has
\begin{equation}\label{eq:component-fp}
 q_{\mathcal P}:=\frac{L_\E(J)}{\FP(\E)}
     =\frac{\FP(H_J)}{\FP((H_J)_\E)}
     =\FP(FF^*)\in\OO .
\end{equation}
This number is $1$ if $H_J\in\E$ and at least $2$ otherwise.
It equals $2$ precisely when $FF^*\simeq\one\oplus g$ for an
invertible object $g$ of order two.

More generally, for any nonempty collection of distinct components
of the restriction, the sum $q$ of their normalized masses is an
algebraic integer with every conjugate in $(0,q]$. In particular,
\begin{equation}\label{eq:jones-values}
     q<4\quad\Longrightarrow\quad
     q=4\cos^2(\pi/n)\quad\text{for some integer }n\ge3 .
\end{equation}
\end{theorem}
\begin{proof}
In the notation of Proposition~\ref{prop:component-norms} we have
$J\simeq\widetilde JF$ and, by \eqref{eq:induced-end},
$\widetilde J\widetilde J^*\simeq(H_J)_\E$. Apply
\eqref{eq:cyclic-block} to move the first factor to the end.
The remaining calculation takes place in a diagonal block, where
Frobenius--Perron dimension is multiplicative. We get
\begin{align*}
 \FP(H_J)
    &=\FP(\widetilde JFF^*\widetilde J^*)
      =\FP(FF^*\widetilde J^*\widetilde J)\\
    &=\FP(FF^*)\,\FP(\widetilde J^*\widetilde J)
      =\FP(FF^*)\,\FP((H_J)_\E).
\end{align*}
Together with \eqref{eq:restriction} this proves \eqref{eq:component-fp}.
In particular the ratio is an algebraic integer since $FF^*$ is
an object of a fusion category.

The unit occurs in $FF^*$ once by simplicity of $F$. It is the only
summand precisely when $q_{\mathcal P}=1$, equivalently $H_J\in\E$
by Proposition~\ref{prop:restriction}. Each additional summand has
dimension at least one. If $q_{\mathcal P}=2$, the unique additional
summand is invertible and is self-dual since $FF^*$ is self-dual.
This gives the stated characterization.

The conjugate bound works for any simple $F\in\A_{ij}$ in a
multifusion category. Take the left multiplication matrix
$M=L_F$ as in \eqref{eq:cyclic-block}, with entries
\[
             M_{S,T}=\dim_\CC\Hom(S,FT),
       \qquad S\in\Irr\A_{ii},\quad T\in\Irr\A_{ji}.
\]
Rigidity identifies this Hom space with $\Hom(F^*S,T)$, so
$L_{F^*}=M^t$. Thus the fusion matrix of $FF^*$ on $\A_{ii}$ is
$MM^t$. It is positive semidefinite with spectral radius $\FP(FF^*)$.
Since its characteristic polynomial has integer coefficients, every conjugate of
$\FP(FF^*)$ is an eigenvalue and hence lies in $(0,\FP(FF^*)]$,
where zero is excluded since embeddings are injective.

Apply this to each $F_{\mathcal P}$ in the chosen collection.
Every embedding of $\QQ(q)$ extends to the field generated by all
the $q_{\mathcal P}$. Adding the corresponding inequalities gives
$0<\sigma(q)\le q$. Lemma~\ref{lem:kronecker} now gives
\eqref{eq:jones-values}.
\end{proof}

If the restriction has $r$ components and $b$ of the functors
$F_{\mathcal P}$ fail to be equivalences, summing
\eqref{eq:component-fp} gives
\[
           \frac{\FP(\C)}{\FP(\E)}
              =\sum_{\mathcal P}q_{\mathcal P}\ge r+b .
\]
For the regular module this refines \cite[Remark 8.16]{ENO}.
In that case an index below $r+1$ forces $b=0$, equivalently
$\C_{\rm ad}\subseteq\E$, and the index is $r$. Here $\C_{\rm ad}$
is the adjoint subcategory, generated by $XX^*$ for all simple $X$. For instance,
in $\Rep(S_3)$ the two-dimensional simple $X$ forms a singleton
right coset for $\E=\langle\operatorname{sgn}\rangle$.
Its normalized mass is $4/2=2$.

\begin{remark}[The unitary interpretation]\label{rem:coset-trace}
Let $F\in\A_{ij}$ be simple in a unitary multifusion category,
for instance the functor of Proposition~\ref{prop:component-norms}
when its linking category is unitary. Rescale the duality maps
inversely so that $\ev_F:F^*F\to\one_j$ is a coisometry. This is
possible because $\ev_F\ev_F^\dagger$ is a positive nonzero scalar
on $\one_j$. The unit $\coev_F:\one_i\to FF^*$ and product
$1_F\tens\ev_F\tens1_{F^*}$ make $A=FF^*$ a unitary Frobenius
algebra ($Q$-system) in $\A_{ii}$
\cite[Example~3.9]{CHJP}. It is connected since
$\Hom(\one_i,A)\simeq\End(F)=\CC$. For $F=F_{\mathcal P}$
the $Q$-system correspondence \cite{Longo,LR} identifies the normalized
mass with the index of an irreducible subfactor $N\subseteq M$.
Indeed, by the realization explained in Section~\ref{sec:algebra-index}
we have
\[
           [M:N]=d_A=\FP(A)=q_{\mathcal P},
\]
where $d_A$ is the canonical spherical dimension and the last equality
is \eqref{eq:component-fp}. Thus Jones' index theorem \cite{Jones} gives
\eqref{eq:jones-values} for one component. In a unitary fusion category
the normalized mass of a double coset is a sum of these indices, by
Section~\ref{sec:double} and the unitarization in
Section~\ref{sec:algebra-index}. The algebraic proof also handles
sums without unitarity.
\end{remark}

\begin{example}[Categorical indices]
For general complex fusion categories the gap and the criterion for
equality with one can both fail for squared norms. Take
$\E=\Vect$ in $\mathcal F\bo\mathcal F^\sigma$, where $\mathcal F$
is the unitary Fibonacci category and $\mathcal F^\sigma$ its
Yang--Lee conjugate \cite[Remark 8.26]{ENO}. Let $X$ be the external
product of the two nonunit simples. Then
$|X|^2=(3+\sqrt5)(3-\sqrt5)/4=1$, although $XX^*$ contains all four
simples. The nonunit Yang--Lee simple alone gives a singleton coset
with squared norm $(3-\sqrt5)/2<1$. Its external product with the
two-dimensional simple of $\Rep(S_3)$ gives a singleton with squared
norm $6-2\sqrt5\in(1,2)$.
\end{example}

\section{Double cosets and an intersection formula}\label{sec:double}
Let $\D,\E\subseteq\C$ be fusion subcategories. A $\D$--$\E$
double coset $\B=\D X\E$ consists of the simple constituents of $UXV$
for a fixed simple $X$ and varying $U\in\D$, $V\in\E$, together
with their finite direct sums \cite[\S2]{BB}. Put
\[
       \mu(\B)=\sum_{K\in\Irr\B}|K|^2,\qquad
       \FP(\B)=\sum_{K\in\Irr\B}\FP(K)^2 .
\]

\begin{corollary}\label{cor:double-cosets}
For either $\mathcal H=\D$ or $\mathcal H=\E$ one has
\[
    \frac{\mu(\B)}{\dim(\mathcal H)}\in\OO,\qquad
    \frac{\FP(\B)}{\FP(\mathcal H)}\in\OO .
\]
The second quotient satisfies \eqref{eq:jones-values}. Its possible
values below four, as the categories and coset vary, are exactly
the Jones index values $4\cos^2(\pi/n)$, $n\ge3$.
\end{corollary}
\begin{proof}
The subcategory $\B$ is stable under left multiplication by $\D$,
so it is a union of right $\D$-cosets, disjoint on simple classes.
For the regular module the intrinsic squared norms before restriction
are the ordinary squared norms of $\C$. Thus
\[
    \frac{\mu(\B)}{\dim(\D)}
       =\sum_{\mathcal P\subseteq\B} c_{\mathcal P},\qquad
    \frac{\FP(\B)}{\FP(\D)}
       =\sum_{\mathcal P\subseteq\B} q_{\mathcal P},
\]
where $\mathcal P$ runs through those right cosets.
Proposition~\ref{prop:component-norms} gives the first integrality
assertion. Theorem~\ref{thm:component-gap} applies to the entire
second sum. To interchange the subcategories, dualize the double
coset to $\E X^*\D$ and use invariance of both masses under duality.

For each $n\ge3$ take $\D=\E=\Vect$ in the $\mathrm{SU}(2)$
Verlinde category of level $n-2$. The fundamental simple has fusion
graph $A_{n-1}$ and hence dimension $2\cos(\pi/n)$ in the
Frobenius--Perron normalization
\cite[Examples 4.10.6 and 8.18.5, Exercise 4.10.7]{EGNO}.
Its singleton coset realizes the indicated value.
\end{proof}

Brugui\`eres and Burciu deduced the Frobenius--Perron divisibility
in \cite[Remark 2.5]{BB} from \cite[Remark 8.17]{ENO}.
For right $\E$-cosets the categorical divisibility refines
\cite[Theorem 3.1]{Yu} by decomposing the index into algebraic integers
\[
       \frac{\dim(\C)}{\dim(\E)}
           =\sum_{\mathcal P}|F_{\mathcal P}|^2 .
\]
Here $\mathcal P$ ranges over the components of the regular module
restricted to $\E$.

There is a second way to view a double coset. Retaining both actions
makes it a single indecomposable component. This gives a simultaneous
normalization involving the dimensions of both subcategories.
When $XX^*\in\D$, the result also gives a categorical version of
the group identity
\[
             \frac{|DxE|}{|D|}=[E:x^{-1}Dx\cap E].
\]

\begin{proposition}\label{prop:intersection}
Let $\B=\D X\E$ with $X$ simple. Then
\begin{equation}\label{eq:bi-index}
 \frac{\dim(\C)\,\mu(\B)}{\dim(\D)\dim(\E)}\in\OO,\qquad
 \frac{\FP(\C)\,\FP(\B)}{\FP(\D)\FP(\E)}\in\OO .
\end{equation}
The second quotient satisfies \eqref{eq:jones-values}.
If $XX^*\in\D$, let $\D^X$ consist of the summands of $X^*UX$ for
$U\in\D$ and put $\mathcal H=\D^X\cap\E$. Then
\begin{equation}\label{eq:intersection}
 \frac{\mu(\B)}{\dim(\D)}=\frac{\dim(\E)}{\dim(\mathcal H)},
 \qquad
 \frac{\FP(\B)}{\FP(\D)}=\frac{\FP(\E)}{\FP(\mathcal H)} .
\end{equation}
\end{proposition}
\begin{proof}
\emph{The two actions.}
Let $\N$ denote $\C$ with the action of $\C\bo\C^{\op}$ given
by $(U\bo V)K=UKV$. Here $\op$ reverses the tensor product.
Restriction to $\C\bo\Vect$ gives the regular module, which is
indecomposable. In particular $\N$ is itself indecomposable.
Equations~\eqref{eq:component-norms} and~\eqref{eq:restriction}
show that, for $K$ simple, the two ratios
\[
       \frac{|K|^2_\N}{|K|^2},\qquad
       \frac{\FP_\N(K)^2}{\FP(K)^2}
\]
are independent of $K$. Summing the respective numerators over
$K$ gives $\dim(\C)^2$ and $\FP(\C)^2$. We obtain
\begin{equation}\label{eq:two-actions}
       |K|^2_\N=\dim(\C)|K|^2,\qquad
       \FP_\N(K)^2=\FP(\C)\FP(K)^2.
\end{equation}
On restricting $\N$ instead to $\D\bo\E^{\op}$, the component of
$X$ is precisely $\B$. Formula~\eqref{eq:two-actions} identifies
the two quotients in \eqref{eq:bi-index} with $c_{\B}$ and $q_{\B}$
for this restriction, proving the first assertions.

\emph{The intersection.}
Now assume $XX^*\in\D$. The category $\D^X$ contains $\one$ as a
summand of $X^*X$, is closed under duality, and is closed under
tensor products because
\[
        (X^*UX)(X^*VX)\simeq X^*(UXX^*V)X,\qquad U,V\in\D.
\]
Thus $\D^X$ and $\mathcal H$ are fusion subcategories. Moreover
$X\mathcal H\subseteq\D X$ since $X(X^*UX)\simeq(XX^*U)X$.
It follows that the component of $X$ in $\B$ after further restriction
to $\D\bo\mathcal H^{\op}$ is $\D X$.

The internal end of $X$ in the $\D\bo\E^{\op}$-module category $\B$
is already supported on $\D\bo\mathcal H^{\op}$. Indeed, for simple
$U\in\D$ and $V\in\E$ the space determining the multiplicity of
$U\bo V$ is
\[
           \Hom_\C(UXV,X)\simeq\Hom_\C(V,X^*U^*X),
\]
where we use a right dual isomorphic to the indicated left dual.
If this space is nonzero then $V\in\mathcal H$. Hence the further
restriction preserves the individual squared norms and module dimensions
on $\D X$, by Lemma~\ref{lem:admissible-corner} and
Proposition~\ref{prop:restriction}. In particular
\[
 \sum_{K\in\Irr(\D X)} |K|^2_{\B}=\dim(\D)\dim(\mathcal H),\qquad
 \sum_{K\in\Irr(\D X)} \FP_{\B}(K)^2=\FP(\D)\FP(\mathcal H).
\]
On all of $\B$ the corresponding sums have $\E$ in place of
$\mathcal H$.

To take ratios of these sums, we may replace the weights in $\B$
by the ordinary weights of $\C$. Indeed, passing from $\B$ to
$\N$ multiplies each family by a constant independent of $K$ by
\eqref{eq:component-norms} and \eqref{eq:restriction}, and passing
from $\N$ to $\C$ does the same by \eqref{eq:two-actions}. Thus
\[
 \frac{\mu(\B)}{\mu(\D X)}=\frac{\dim(\E)}{\dim(\mathcal H)},
 \qquad
 \frac{\FP(\B)}{\FP(\D X)}=\frac{\FP(\E)}{\FP(\mathcal H)}.
\]
Finally, $XX^*\in\D$ gives $\mu(\D X)=\dim(\D)$ and
$\FP(\D X)=\FP(\D)$ by \eqref{eq:local-sum} and \eqref{eq:coset}.
\end{proof}

For a pointed category with group of simple objects $G$ and
subcategories corresponding to $D,E\le G$, the hypothesis is automatic.
The subcategory $\D^X$ corresponds to $x^{-1}Dx$ for the label
$x$ of $X$, and both formulas give the group identity above.

Under the hypothesis $XX^*\in\D$ both quotients in \eqref{eq:intersection}
are $d$-numbers. Indeed, they are algebraic integers by
Corollary~\ref{cor:double-cosets}. By \cite[Corollaries 1.3--1.4]{O}
the dimensions of $\E$ and $\mathcal H$ in either normalization
generate Galois-invariant ideals in $\OO$. The same holds for their
quotient, as required.

\section{Small masses and subcategory indices}\label{sec:small}

There are two steps in passing from the restriction formula to the
list of small subcategory indices. First we compare the two traces
of a simple module functor with the Perron eigenvector of its graph.
Then we use the extra arithmetic condition on the index of a fusion
subcategory.

\subsection{A comparison on a tree}
Let $F\in\A_{ij}$ be simple and put
\[
                     q=\FP(FF^*),\qquad c=|F|^2 .
\]
Take the bipartite graph on $\Irr\A_{ii}$ and $\Irr\A_{ji}$ with
$\dim_\CC\Hom(S,FT)$ edges between $S$ and $T$. We keep the two
copies of the vertex set separate when $i=j$. Let $\Gamma$ be the
component of $\one_i$, with adjacency matrix $A$. Its even vertices
are the simple objects of $\langle FF^*\rangle$. Indeed, a walk of
length $2k$ from the root amounts to a choice of constituents in
the successive multiplications forming $(FF^*)^k$, and $FF^*$ is
self-dual. The even block of $A^2$ is therefore the fusion matrix of
$FF^*$ on this subcategory. In particular, the spectral radius of
$A$ is $\sqrt q$.

\begin{lemma}\label{lem:small-vertex}
If $q$ is an integer, then $c=q$. If $q<4$, then $c$ is Galois
conjugate to $q$.
\end{lemma}
\nopagebreak[3]
\begin{proof}
The even block of $A^2$ is irreducible, as any two even vertices
are joined by an even walk. Its Perron eigenvector, normalized
at $\one_i$, has entries $\FP(S)$. When $q$ is an integer this
normalized vector is rational, by uniqueness and linear algebra
over $\QQ$. Its entries are algebraic integers, hence integers.
The category $\langle FF^*\rangle$ is then integral and therefore
pseudo-unitary \cite[Proposition 8.24]{ENO}. Applying
Lemma~\ref{lem:admissible-corner} to $F$ over this category gives
$c=q$.

Now suppose $q<4$. We shall obtain an eigenvector of $A$ with no
zero coordinate and eigenvalue $\lambda$ satisfying $\lambda^2=c$.
Since $\|A\|<2$, the graph is a path or a tree with a single
trivalent vertex. To see this, observe that a double edge, a cycle
and a star with four leaves all have norm two. If two vertices
branch, the path between them together with two more edges at each
end also has norm two. A positive eigenvector takes value two along
the path and one at each of the four leaves. Any of these subgraphs
would force $\|A\|\ge2$.

Use the comparisons of Section~\ref{sec:supports}. Rescale the
comparison on the multiplying object $F$ so that
$\tau_F=\tau'_F=\lambda$, possible since their product is $c\ne0$.
Use the identity at $\one_i$ and the dual comparison $(p_F^{-1})^*$
at its unique neighbor $F^*$. Then $B_{\one_i,FF^*}$ fixes
coevaluation, which spans the root edge space. Starting there, choose
the comparison at each new vertex so that
\[
                       B_{S,FT}=\id_{\Hom(S,FT)}
\]
on its edge to the preceding vertex. Here $S$ is always the even
endpoint. Each edge space is one-dimensional, and rescaling the new
comparison multiplies this operator by the scalar or its inverse.
The tree condition ensures that each step imposes just one equation.
The comparison on the multiplying object stays fixed. If $i=j$, we
allow the two vertex copies of a label and its occurrence as multiplier
to carry independent comparisons.

Rigidity identifies $B_{S,FT}$ with $B_{F^*S,T}$, so its inverse
transpose $B_{T,F^*S}$ is also the identity. The first trace
decompositions of $FT$ and $F^*S$ now give
\[
             \lambda\tau_T=\sum_{S\sim T}\tau_S,\qquad
             \lambda\tau_S=\sum_{T\sim S}\tau_T .
\]
All coordinates are nonzero, since $\tau_V\tau'_V=|V|^2\ne0$ for
a simple vertex $V$.

It remains to identify the Galois orbit of this eigenvalue.
All conjugates of $\lambda$ are eigenvalues of the symmetric integral
matrix $A$, so they lie in $(-2,2)$. A root $z$ of
$t^2-(\lambda^2-2)t+1$ is consequently a root of unity by
Kronecker's theorem. Its order $n$ is at least three since
$0<\lambda^2<4$. Choose an automorphism of $\overline{\QQ}$ sending
$z$ to $e^{2\pi i/n}$. Extend it to $\CC$ and apply it to the eigenpair.
Changing the signs on one color if necessary gives an eigenvector
for $2\cos(\pi/n)$ with no zero coordinate.

On an arm of the tree number the vertices from the leaf up to and
including the branch vertex. In the path case start at either end
and use the whole path. The eigenvector recurrence gives
\[
               v_j=v_1\frac{\sin(j\pi/n)}{\sin(\pi/n)} .
\]
Since no coordinate vanishes, the numbering stops before $j=n$.
All ratios displayed are positive. The arms meet at a common vertex,
so after normalization at the root the vector is positive throughout.
Its eigenvalue must be $\sqrt q$. Squaring proves the assertion.
\end{proof}

\subsection{Sums of components}
For a nonempty collection of components $\mathcal P$ of $\N|_\E$ set
\[
 c=\sum_{\mathcal P}\frac{\sum_{K\in\Irr\mathcal P}|K|^2_\N}{\dim(\E)},
 \qquad
 q=\sum_{\mathcal P}\frac{\sum_{K\in\Irr\mathcal P}\FP_\N(K)^2}{\FP(\E)} .
\]

\begin{proposition}\label{prop:small}
If $q\le4$, then $c$ is Galois conjugate to $q$ and $c\OO=q\OO$.
In particular this holds for either normalization of a double coset
in Corollary~\ref{cor:double-cosets} whenever its Frobenius--Perron
quotient is at most four.
\end{proposition}
\begin{proof}
For each component the two summands are $|F_{\mathcal P}|^2$ and
$\FP(F_{\mathcal P}F_{\mathcal P}^*)$ by
\eqref{eq:component-norms} and \eqref{eq:component-fp}.
Every nonintegral summand of $q$ is at least $q_5=(3+\sqrt5)/2$
by \eqref{eq:jones-values}. Thus at most one summand is
nonintegral. Lemma~\ref{lem:small-vertex} gives conjugacy for this
summand and equality for all the others, so a single automorphism
works for the sum.

For integral $q$ there is nothing more to prove. Otherwise $q<4$
and the restriction on the \emph{sum} in \eqref{eq:jones-values}
gives $q=(1+\zeta)(1+\zeta^{-1})$ for a primitive $n$th root
of unity $\zeta$, $n\ge3$. Every conjugate of $\zeta$ has the
form $\zeta^a$ with $a$ positive and odd, since we can add $n$
when $n$ is odd. Hence $(1+\zeta^a)/(1+\zeta)$ is an algebraic
integer by polynomial division. Interchanging the roots gives
the inverse as well. The same argument with $\zeta^{-1}$ proves
the equality of ideals.
\end{proof}

\subsection{Subcategory indices through five}
The unit coset has mass one. Removing it puts the rest of any
subcategory index at most five in the range of
Proposition~\ref{prop:small}. To determine which sums survive, we use
that the ideal of a subcategory index is Galois invariant.

\begin{corollary}\label{cor:small-indices}
The possible indices $x=\FP(\C)/\FP(\E)\le5$ of fusion subcategories
are exactly
\[
             1,\quad 2,\quad 3,\quad \frac{5+\sqrt5}{2},
             \quad 4,\quad 3+\sqrt3,\quad 5 .
\]
In this range $\dim(\C)/\dim(\E)$ is Galois conjugate to $x$.
\end{corollary}
\begin{proof}
For a proper inclusion the remaining cosets have total normalized
mass $q=x-1\ge1$. Proposition~\ref{prop:small} gives the conjugacy
assertion upon adding one back. For $2<x<5$, \eqref{eq:jones-values}
gives
\[
               x=3+\zeta+\zeta^{-1},\qquad
               \operatorname{ord}(\zeta)=n>3 .
\]
Put $u=\zeta+\zeta^{-1}$, $K=\QQ(x)$, $r=[K:\QQ]=\varphi(n)/2$
and $N=N_{K/\QQ}(x)$. The ring of integers of $K$ is $\ZZ[x]$.
Indeed, the integers in $\QQ(\zeta)$ form $\ZZ[\zeta]$
\cite[Chapter~2]{Wa}. By $\zeta^2=u\zeta-1$ each can be written
$a+b\zeta$ with $a,b\in\ZZ[u]$. A real one must have $b=0$, and
$\ZZ[u]=\ZZ[x]$. Reducing the minimal polynomial of $x$ at zero
now gives $\ZZ[x]/(x)\simeq\ZZ/N\ZZ$.

By \cite[Corollary 1.3]{O} both Frobenius--Perron dimensions defining
$x$ are $d$-numbers. Since $x$ is integral by
Corollary~\ref{cor:double-cosets}, it too is a $d$-number.
Thus $\sigma(x)/x$ is a unit in $\ZZ[x]$ for each $\sigma\in
\operatorname{Gal}(K/\QQ)$. In particular every conjugate of $x$
vanishes modulo $(x)$. Since $u\equiv-3\bmod(x)$, the following
choices of primitive $n$th roots give rational integers divisible by $N$.
\[
\begin{array}{c|c|c|r}
 \text{condition}&\text{root}&\text{conjugate of }x&
      \text{value at }u=-3\\ \hline
 n\text{ odd}&\zeta^2&3+u^2-2&10\\
 n\equiv2\pmod4&-\zeta^2&3-(u^2-2)&-4\\
 4\mid n&-\zeta&3-u&6
\end{array}
\]
For $n=2m$ with $m$ odd, the exponent $m+2$ of the second root is
coprime to $2m$. For odd $n$, the norm $N$ is odd. Otherwise, at a
prime over two dividing $x$ in $\QQ(\zeta)$ we would have
$\zeta^2+\zeta+1=0$ in the residue field. The $n$th roots remain
distinct on reduction because $t^n-1$ is separable in characteristic
two. Hence the reduced $\zeta$ would have order both $n$ and three,
which is impossible. Thus the first row gives $N\le5$, and in all
three cases $N\le6$.

Each conjugate $y$ of $x$ is greater than one and different from
two. Multiplication of the strict inequalities
$y>2\sqrt{y-1}$ yields
\[
          2^r\le 2^r\sqrt{N_{K/\QQ}(x-1)}<N\le6 .
\]
Thus $r\le2$, with $r=1$ if $n\equiv2\pmod4$. For every prime
power $p^a\mid n$ we have $p^{a-1}(p-1)\le4$, so $n\mid120$.
Its divisors $n>3$ with $\varphi(n)\le4$ are $4,5,6,8,10,12$.
The extra condition excludes $10$, and $n=8$ gives $N=7$.
Substitution of the four
remaining orders gives exactly the interior entries of the list.

Pointed categories realize each integer, by taking $\E=\Vect$
in a category of the corresponding order. The Fibonacci category
over $\Vect$ realizes $1+((1+\sqrt5)/2)^2=(5+\sqrt5)/2$. The $E_6$ even part has simple
dimensions $1,1,1+\sqrt3$ \cite[\S1]{EGnear}. Its pointed
subcategory has index $(2+(1+\sqrt3)^2)/2=3+\sqrt3$.
\end{proof}

\section{Indices of connected Frobenius algebras}\label{sec:algebra-index}

For a fusion subcategory the mass of the unit coset is a distinguished
summand in the index. For an inclusion of algebras the entire index
is the dimension of the internal end of a single simple object.
In this setting the values below four exhaust the discrete series.

\subsection{Extension of scalars}
An algebra $R$ in $\C$ is connected if
$\dim_\CC\Hom(\one,R)=1$. Write $\C_R$ for its category of right
modules. We use the term Frobenius algebra for an algebra endowed
with a morphism $\epsilon_R:R\to\one$ such that the pairing
$\epsilon_R m_R$ is nondegenerate. An inclusion need only preserve
the multiplication and unit. We impose no compatibility on the Frobenius
forms. For integrality of the quotient in a more general setting
see \cite[Lemma 2.2]{GP}.

\begin{theorem}\label{thm:algebra-index}
Let $B\hookrightarrow A$ be a unital inclusion of connected Frobenius
algebras in a complex fusion category $\C$. Then
\[
 q=\frac{\FP(A)}{\FP(B)}\ \in\
 \bigl\{4\cos^2(\pi/n):n\in\ZZ,\ n\ge3\bigr\}\ \cup\ [4,\infty).
\]
The same conclusion holds for connected algebras for which $\C_B$
and $\C_A$ are semisimple, in particular for connected separable
algebras. Every displayed value below four occurs for $B=\one$ and
a connected Frobenius algebra $A$ in a unitary fusion category.
\end{theorem}
\begin{proof}
We first explain why semisimplicity holds in the Frobenius case.
Let $R$ denote either algebra and write $m_R,\epsilon_R$ for its
multiplication and Frobenius counit. A proper right ideal
$I\subset R$ cannot contain the image of the unit. Connectedness
and semisimplicity of the underlying category then imply
$\Hom(I,\one)=0$. Consequently the composite
\[
         I\tens R\longrightarrow R\tens R
                   \xrightarrow{m_R}R\xrightarrow{\epsilon_R}\one
\]
is zero, since $m_R(I\tens R)\subseteq I$. Nondegeneracy of the
Frobenius pairing forces $I=0$. Thus $R$ is simple as a right
module and in particular has no nonzero proper two-sided ideal.
By \cite[Theorem 7.1]{CSZ} it is exact. As $\one$ is projective
in $\C$, exactness makes every $R$-module projective. This proves
semisimplicity of $\C_R$. In the separable case the same conclusion
follows directly by splitting the free-module presentation.

Assume henceforth only that both module categories are semisimple
and the algebras connected. The regular right module $R_R$ is
simple because
$\End_{\C_R}(R_R)\simeq\Hom_\C(\one,R)=\CC$.
Every module is a summand of a free one, so $R_R$ generates $\C_R$
as a $\C$-module category. This also proves indecomposability.

Consider extension of scalars
\[
       F:\C_B\longrightarrow\C_A,\qquad
                V\longmapsto V\tens_B A .
\]
The given inclusion makes $A$ a $B$--$A$ bimodule. In the linking
category for $\C,\C_B,\C_A$, put $J=B_B$. In diagram order we have
$JF=A_A$. Every module endomorphism of $F$ is determined by its
component at $J$, since this determines it on all free modules and
then on all summands. Thus evaluation at $J$ embeds $\End(F)$ in
$\End_{\C_A}(A_A)=\CC$. Semisimplicity of the module functor
category shows that $F$ is simple.

By free-module adjunction,
$\Hom_{\C_R}(U\tens R,R)\simeq\Hom_\C(U,R)$.
Thus the two internal ends are
\[
            JJ^*\simeq B,\qquad (JF)(JF)^*\simeq A .
\]
Cyclic symmetry of Frobenius--Perron dimension across blocks
(Section~\ref{sec:blocks}) gives
\begin{align*}
 \FP(A)&=\FP(JFF^*J^*)=\FP(FF^*J^*J)\\
       &=\FP(FF^*)\,\FP(J^*J)=\FP(FF^*)\,\FP(B).
\end{align*}
The two factors $FF^*$ and $J^*J$ in the second line belong to the
endofunctor category of $\C_B$. We have proved
\begin{equation}\label{eq:extension-index}
                         q=\FP(FF^*).
\end{equation}
The argument with the matrix of left multiplication by $F$ in
Theorem~\ref{thm:component-gap} applies to any simple object of a
block. In particular $q$ is an algebraic integer with all its
conjugates in $[0,q]$. Lemma~\ref{lem:kronecker} gives the conclusion.

Finally take the fundamental simple $X$ of $\SU_{n-2}$ as in
Corollary~\ref{cor:double-cosets}, with the unitary choice
$e^{\pi i/n}$ of quantum parameter \cite[Theorem~4.2]{Rowell}.
Normalize its evaluation as in Remark~\ref{rem:coset-trace}.
The resulting $A=XX^*$ is a connected Frobenius algebra.
For $B=\one$ the quotient is $\FP(X)^2=q_n$.
\end{proof}

The same extension of scalars gives the Jones restriction in
\cite[Theorem~1.5(1)]{FI} via the largest eigenvalue of $MM^{\mathsf T}$,
where $M$ is the matrix of $F$. Here \eqref{eq:extension-index} relates
the index to the component indices of Section~\ref{sec:restrict}.

\subsection{Unitary categories and subfactors}
As the unitary fusion category and the inclusion vary, the indices
in Theorem~\ref{thm:algebra-index} are exactly the indices of
finite-depth irreducible subfactors. Indeed $\C_B$ and $\C_A$
admit unitary module category structures up to equivalence, and
$F$ admits a unitary module functor model
\cite[Proposition 5.7 and Lemma 5.12]{CFHPS}. In the resulting
unitary linking category take the multifusion subcategory generated
by $F$, $F^*$ and the two simple units. We retain distinct copies of
the units even when the two module categories are equivalent.

With its standard unitary dual functor relative to the generator
$F$, this gives a finite-depth standard invariant
\cite[\S2.4 and Definition~2.23]{BCEGP}. The realization theorem
\cite[Theorem~5.1]{BCEGP} yields a hyperfinite $\mathrm{II}_1$
multifactor inclusion $N\subseteq M$. The two simple units imply
that $N$ and $M$ are factors. The endomorphisms of the generating
bimodule identify $N'\cap M$ with $\End(F)=\CC$. The index is the
square of the statistical dimension of that bimodule, hence $\FP(FF^*)$ by
unitarity. Conversely, given a finite-depth irreducible subfactor,
take the canonical $Q$-system $A={}_N L^2(M)_N$ in the $N$--$N$
even part and $B=\one$. Irreducibility gives connectedness and
$\FP(A)=[M:N]$.

This correspondence concerns the set of numerical indices.
For instance, the classification of standard invariants through
$5\frac14$ \cite{AMP} applies to their unitary realizations.
It does not classify pairs of algebra objects in a prescribed
category. Already $q_5=(3+\sqrt5)/2$ occurs for algebras but is
absent from the subcategory list of Corollary~\ref{cor:small-indices}.

Our companion paper \cite{FI} studies the full set $\mathcal I$ of
connected Frobenius algebra indices in complex fusion categories,
without assuming unitarity. For the set $\mathcal S$ of finite-depth
irreducible subfactor indices, \cite[Theorem~1.1]{FI} gives
\[
 \mathcal I\cap(4,1+q_{14}]=\mathcal S\cap(4,1+q_{14}]
 =\left\{\frac{5+\sqrt{13}}2,\ \eta,\ \frac{5+\sqrt{17}}2,\
           3+\sqrt3,\ \frac{5+\sqrt{21}}2\right\},
\]
where $\eta$ is the largest root of $T^3-8T^2+17T-5$. These are,
in order, the indices of the Haagerup, extended Haagerup,
Asaeda--Haagerup, $3311$ and $2221$ subfactors. The notation $q_n$
in \cite{FI} corresponds to $1+q_n$ here.

\subsection{Accumulation of indices}
The interval $[4,\infty)$ in Jones' theorem \cite{Jones} cannot be
recovered even by taking limits of the Frobenius--Perron indices
above and varying the complex fusion category.

\begin{corollary}\label{cor:well-order}
The indices of Theorem~\ref{thm:algebra-index} and the sums of normalized
masses in Theorem~\ref{thm:component-gap}, including the double-coset
quotients of Corollary~\ref{cor:double-cosets} with either denominator,
form a well-ordered subset of the real line. Its closure is countable
and nowhere dense.
\end{corollary}
\begin{proof}
Each of these numbers $q$ is a sum of dimensions $\FP(FF^*)$.
It is a cyclotomic integer by \cite[Corollary~8.54]{ENO}.
The conjugate bound in the proof of Theorem~\ref{thm:component-gap}
gives $q=\max_\sigma|\sigma(q)|$, the house of $q$. The theorem
of Bajpai, Das, Kedlaya and Mello \cite{BDKM} on the well-ordering
of houses of cyclotomic integers therefore applies.

Write $S$ for our subset of this well-ordered set. For each
$x\in\overline S$, the set of elements of $S$ strictly greater than
$x$ is either empty or has a least element. Thus there is an
$\varepsilon_x>0$ for which $(x,x+\varepsilon_x)$ misses $S$,
and hence also $\overline S$. These open intervals are pairwise
disjoint. Choosing a rational point in each gives an injection of
$\overline S$ into $\QQ$. In particular $\overline S$ has empty
interior.
\end{proof}

For the algebra indices alone, \cite[Theorem~1.3]{FI} gives a
more precise restriction. The only possible accumulation points
of $\mathcal I\cap(4,6]$ are $5$, $3+2\sqrt2$ and $6$.

The choice of dimension is essential. For $\E=\Vect$, the external
powers of the nontrivial Yang--Lee simple have squared norms
$((3-\sqrt5)/2)^k$. Their categorical coset masses form a strictly
decreasing sequence.

\section{Galois conjugacy of normalized class sizes}\label{sec:galois}

We now turn from indices to conjugacy classes. The link between the
two in a braided category will be made explicit in
Section~\ref{sec:classes}. For a general fusion category we obtain the
restriction on class sizes by a different argument. In the spherical
case the symmetry of the modular matrix of the center expresses a
normalized class size in terms of a character and a formal codegree.
To pass to arbitrary fusion categories, we identify exactly which
classes of the sphericalization come from the original category.

Recall that $F:\cZ(\C)\to\C$ is the forgetful functor and $I$ its right
adjoint. Write $d_X=\FP(X)$, both in $\C$ and in its center, and
$\Delta=\FP(\C)$. Let $[V:U]$ denote the multiplicity of a simple $U$
in $V$. By adjunction the multiplicity of a class $Z$ is
\[
           m_Z=[I(\one):Z]=[F(Z):\one].
\]
We shall use two counts, with $Z$ ranging over the distinct classes,
\begin{equation}\label{eq:class-sums}
 \sum_Z m_Z^2=\operatorname{rank}\C,\qquad
 \sum_Z m_Zd_Z=\Delta .
\end{equation}
Indeed, the left and right adjoints of $F$ have the same
multiplicities by semisimplicity. The induction formula
$FI(\one)\simeq\bigoplus_{Y\in\Irr\C}YY^*$ of
\cite[Proposition~5.4]{ENO} thus applies to $I$. Counting copies
of $\one$ gives the first equality. Taking Frobenius--Perron
dimensions gives the second, since $F$ preserves them by uniqueness
of the positive character \cite[Lemma~8.3]{ENO}.

We use left duals and outgoing half-braidings. For $Z=(V,\gamma)$
our conventions are $\gamma_X:VX\to XV$ and
$c_{Z,W}=\gamma_{F(W)}$ in the center.

\subsection{The spherical case}
For a pivotal category with commutative Grothendieck ring, Burciu
proved a Galois permutation formula for the ratios of categorical
class dimensions to the global dimension
\cite[Proposition~14]{BurGal}. Here we need the Frobenius--Perron
ratios, which can differ from the categorical ones even when $\C$
is spherical. We also have to keep track of the multiplicities when
the Grothendieck ring is noncommutative.

For now, fix a spherical structure on $\C$ and write $\dim$ for
spherical dimension. Work over $\overline{\QQ}$ with the split
semisimple algebra $K_0(\C)\otimes_\ZZ\overline{\QQ}$. For an
irreducible representation $E$, its formal codegree $f_E$ is the
scalar by which the central
element
\[
             \sum_{X\in\Irr\C}\tr_E([X])[X^*]
\]
acts on $E$. For $W\in\cZ(\C)$ the element $[F(W)]$ is central by
the half-braiding. Its scalar on $E$ is
$\chi_E(W)=\tr_E([F(W)])/\dim_{\overline{\QQ}}E$.
Thus $\chi_E$ is a one-dimensional character of $K_0(\cZ(\C))$.

By \cite[Example~2.9 and Theorem~2.13]{OstrikRank3}, the classes are
indexed by the irreducible representations $E$ and satisfy
\[
 m_{Z_E}=\dim_{\overline{\QQ}} E,\qquad
 \dim Z_E=\frac{\dim(\C)}{f_E},\qquad
 \chi_E(W)=\frac{S_{Z_E,W}}{\dim Z_E},
\]
where $S_{A,B}=\operatorname{Tr}(c_{B,A}c_{A,B})$ is computed using
the induced spherical structure on the center, without normalization.
Consequently $\chi_E(Z_D)/f_E=S_{Z_E,Z_D}/\dim(\C)$ is symmetric
in the two representations $E,D$. Take for $D$ the Frobenius--Perron
character $p$ and put $P=Z_p$. We have $f_p=\sum_Xd_X^2=\Delta$
and $\chi_p(W)=d_W$, so the symmetry gives
\begin{equation}\label{eq:gal-pair}
 \frac{d_{Z_E}}{\Delta}
 =\frac{\chi_p(Z_E)}{f_p}
 =\frac{S_{P,Z_E}}{\dim(\C)}
 =\frac{\chi_E(P)}{f_E}.
\end{equation}

The last quotient lets us keep the basis element $[P]$ fixed even
when a Galois automorphism moves $p$. Indeed, for
$\sigma\in\operatorname{Gal}(\overline{\QQ}/\QQ)$ let $E^\sigma$
be obtained by applying $\sigma$ to the representation matrices on
the integral basis. The structure constants and the matrix of
$K_0(F)$ are integral, whence
\[
   \sigma(f_E)=f_{E^\sigma},\qquad
   \sigma(\chi_E(P))=\chi_{E^\sigma}(P).
\]
It follows that $\sigma(d_{Z_E}/\Delta)=d_{Z_{E^\sigma}}/\Delta$.
Write $\sigma_{\mathrm{sph}} Z_E=Z_{E^\sigma}$ for this permutation.
Entrywise conjugation respects equivalence of representations,
composition of automorphisms and degrees. Thus we have an action
with the desired formulas for the chosen spherical structure.

\subsection{Classes in the sphericalization}
For an arbitrary $\C$ let $\widetilde\C$ be its sphericalization
\cite[\S2.4.4]{DGNO}. An object is a pair $(X,a)$ with an
isomorphism $a:X\to X^{**}$ satisfying $a^{**}a=\delta_X$, where
$\delta:\id\to(-)^{****}$ is the canonical tensor isomorphism.
A morphism $h:(X,a)\to(Y,b)$ satisfies $bh=h^{**}a$.
The maps $a$ give the spherical pivotal structure.
Each simple of $\C$ has two lifts, differing by sign, and these
exhaust the simples of $\widetilde\C$. The tensor functor
$U:\widetilde\C\to\C$ forgetting $a$ preserves Frobenius--Perron
dimension, so $\FP(\widetilde\C)=2\Delta$. Write
$\widetilde F:\cZ(\widetilde\C)\to\widetilde\C$ for the other
forgetful functor.

The object $\varepsilon=(\one,-\id)$ in $\widetilde\C$ has a lift
$\widehat\varepsilon$ to its center with the trivial half-braiding.
Indeed, $\varepsilon(X,a)$ and $(X,a)\varepsilon$ both identify
with $(X,-a)$, so the identity of $X$ gives the required map.
In particular $[\varepsilon]$ is a central involution in
$K_0(\widetilde\C)$. Its two eigenvalues distinguish two sets of
classes in the spherical parametrization.

Shimizu identified the comparison with the double dual on the
adjoint object in the pivotal cover as the Drinfeld isomorphism
\cite[\S6.1 and Proposition~6.4]{Shimizu}. For each class we verify
the fourth-dual condition required in the sphericalization and
determine the sign of the corresponding representation.

\begin{lemma}\label{lem:classes-sph}
Each class $Z=(V,\gamma)$ of $\C$ has a canonical lift
$\widetilde Z=((V,u_Z),\gamma)$ to a class of $\widetilde\C$,
where $u_Z$ is the Drinfeld isomorphism of $Z$.
The lift preserves size and multiplicity. It identifies the classes
of $\C$ with precisely the classes $Z_E$ for which $[\varepsilon]$
acts as $-1$ on $E$.
\end{lemma}

\begin{proof}
We suppress the canonical tensor and duality identifications.
The half-braiding $\gamma^{(2)}$ of $Z^{**}$ satisfies
\begin{equation}\label{eq:half-braiding-dual}
                 \gamma^{(2)}_{X^{**}}=(\gamma_X)^{**}.
\end{equation}
For $X=F(W)$ this follows from compatibility of the braiding with
duals \cite[Exercise~8.9.2]{EGNO}, applied twice. Naturality passes the
identity to summands, and every $X$ is a summand of $FI(X)$.
Applying the identity twice, monoidality and naturality of $\delta$
give
\[
 \gamma^{(4)}_{X^{****}}(\delta_V\tens\delta_X)
                  =(\delta_X\tens\delta_V)\gamma_X .
\]
By naturality of $\gamma^{(4)}$ in $\delta_X$ we can cancel
$\delta_X$. Hence $\delta_V:Z\to Z^{****}$ is central.

The Drinfeld isomorphism \cite[(8.30) and Proposition~8.10.6]{EGNO} is
\[
 u_Z=(\ev_V\tens\id_{V^{**}})
       (\gamma_{V^*}\tens\id_{V^{**}})(\id_V\tens\coev_{V^*}).
\]
Every $f:V\to\one$ in $\C$ satisfies
\begin{equation}\label{eq:drinfeld-unit}
 f^{**}u_Z=\ev_V\gamma_{V^*}(\id_V\tens f^*)
         =\ev_V(f^*\tens\id_V)=f .
\end{equation}
Indeed $(\id_{V^*}\tens f^{**})\coev_{V^*}=f^*$, and the middle
equality uses naturality of $\gamma$ at $f^*:\one\to V^*$.
In particular $f$ need not be central. Both $u_Z^{**}u_Z$ and
$\delta_V$ are central isomorphisms, so simplicity gives
$u_Z^{**}u_Z=\lambda\delta_V$. Choosing $f\ne0$, which is possible
since $Z$ is a class, gives
\[
      f=f^{****}u_Z^{**}u_Z=\lambda f^{****}\delta_V=\lambda f .
\]
Thus $u_Z^{**}u_Z=\delta_V$.

For $(X,a)\in\widetilde\C$, centrality of $u_Z$ followed by
naturality in $a$ gives
\[
 (\gamma_X)^{**}(u_Z\tens a)
   =\gamma^{(2)}_{X^{**}}(u_Z\tens a)
   =(a\tens u_Z)\gamma_X .
\]
Hence each $\gamma_X$ is a morphism in $\widetilde\C$. The
half-braiding axioms follow by faithfulness of $U$. A morphism
between two such lifts intertwines their original half-braidings
since each simple of $\C$ has a lift. Thus the lifts are simple
and distinct. They preserve size since $U\widetilde F(\widetilde Z)=F(Z)$.
By \eqref{eq:drinfeld-unit} every $f:V\to\one$ lifts for $u_Z$,
and only zero lifts for $-u_Z$. Adjunction now gives the multiplicity.

The double braiding of $\widetilde Z$ with $\widehat\varepsilon$
is trivial since $\gamma_\one$ is the unit identification.
If $\widetilde Z=Z_E$, then
\[
 \chi_E(\widehat\varepsilon)
      =\frac{S_{Z_E,\widehat\varepsilon}}{\dim Z_E}
      =\dim\widehat\varepsilon=-1.
\]
This is the scalar by which $[\varepsilon]$ acts on $E$.
In the regular representation of
$K_0(\widetilde\C)\otimes_\ZZ\overline{\QQ}$,
multiplication by $[\varepsilon]$ interchanges the two lifts of each
simple of $\C$. Its negative eigenspace thus has dimension
$\operatorname{rank}\C$. Each irreducible $E$ with negative sign
contributes $(\dim_{\overline{\QQ}}E)^2$ to this dimension, since
it occurs in the regular representation with multiplicity
$\dim_{\overline{\QQ}}E$. The lifted classes alone contribute
$\sum_Z m_Z^2=\operatorname{rank}\C$ by \eqref{eq:class-sums}.
This proves the assertion about the image.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gal}]
For every $\C$, including one that admits a spherical structure,
we define $\sigma_*$ using the specified spherical structure on
$\widetilde\C$. The condition that $[\varepsilon]$ act as $-1$
is Galois invariant. Hence Lemma~\ref{lem:classes-sph} gives a
unique action on classes of $\C$ satisfying
\[
                  \widetilde{\sigma_* Z}
                  =\sigma_{\mathrm{sph}}\widetilde Z .
\]
It preserves multiplicities. The spherical formula applied upstairs
gives $d_{\sigma_*Z}/(2\Delta)=\sigma(d_Z/(2\Delta))$. Cancelling
the factor of two gives the required identity.

For each simple $X$ of $\C$, the number $2d_X$ is an eigenvalue
of the symmetric integral fusion matrix of $X\oplus X^*$. Hence
$d_X$ is totally real. Every conjugate of $\Delta=\sum_Xd_X^2$
is positive, since the unit contributes one. For any $\sigma$ and
$Z$, the permutation assertion gives a class $Z'$ such that
\[
                    \sigma(d_Z)=\sigma(\Delta)\,\frac{d_{Z'}}{\Delta}>0 .
\]
The fusion matrix of $Z$ in $\cZ(\C)$ has spectral radius $d_Z$,
so all conjugates of this algebraic integer belong to $(0,d_Z]$.
Lemma~\ref{lem:kronecker} gives the restriction below four.

For sharpness, in a nondegenerate braided fusion category the center
is the product with the reverse braided category
\cite[Proposition~3.7]{DGNO}, and the forgetful functor sends
$X\bo Y$ to $XY$. The classes are precisely $X\bo X^*$ with $X$
simple, by adjunction. For $n\ge3$ the fundamental simple $X$ in
the modular category $\SU_{n-2}$ has dimension $2\cos(\pi/n)$
\cite[Examples~4.10.6 and 8.18.5, Exercise~4.10.7]{EGNO}.
The class $X\bo X^*$ has size $q_n$.
\end{proof}

\subsection{The fusion matrix of a Galois translate of the unit}
Fix $\sigma$ and use the action just constructed. For a fusion
subcategory $\D\subseteq\C$ let $p_\D$ be the linear projection
on the Grothendieck algebra that discards the basis elements outside
$\D$. The following restriction identity will let us recognize which
subcategories contribute to $\rho_\sigma$.

\begin{proposition}\label{prop:galois-matrix}
Put $y_\sigma(\C)=[F(\sigma_*\one)]$. On every irreducible
representation $E$ of the Grothendieck algebra of $\C$, the central
element $y_\sigma(\C)$ acts by the scalar
\begin{equation}\label{eq:ratio-eigenvalue}
                         \frac{f_E}{\sigma(f_E)} .
\end{equation}
Its matrix of left multiplication in the simple basis is symmetric
positive definite, and each connected block has determinant one.
For every fusion subcategory $\D\subseteq\C$ one has
\begin{equation}\label{eq:ratio-restrict}
                  p_\D y_\sigma(\C)=y_\sigma(\D).
\end{equation}
For every $\sigma$ there are exactly $|U(\C)_{\rm ab}|$ classes
of size $\rho_\sigma$. All have multiplicity one and underlying
object isomorphic to $F(\sigma_*\one)$.
\end{proposition}
\begin{proof}
\emph{Classes of a fixed ratio.}
Theorem~\ref{thm:gal} gives
$d_{\sigma_*Z}=\rho_\sigma\,\sigma(d_Z)$. Thus $\sigma_*$ maps
classes of size one bijectively onto those of size $\rho_\sigma$.
By adjunction, a class of size one has underlying object $\one$
and multiplicity one. Conversely every half-braiding on $\one$
defines such a class. The half-braidings are tensor automorphisms
of $\id_\C$, distinct up to isomorphism since $\one$ is simple.
There are $|\Hom(U(\C),\CC^\times)|=|U(\C)_{\rm ab}|$ choices
\cite[Proposition~2.3(iii)]{DGNO}.

\smallskip\noindent
\emph{The scalar on a simple representation.}
First work in a spherical category and let $Z_D$ be any class of
size one. Then $\chi_E(Z_D)=1$ for every $E$. Applying the
symmetry preceding \eqref{eq:gal-pair} twice gives
\[
 \frac{\chi_E(Z_{D^\sigma})}{f_E}
   =\frac{\chi_{D^\sigma}(Z_E)}{f_{D^\sigma}}
   =\sigma\!\left(\frac{\chi_D(Z_E)}{f_D}\right)
   =\sigma\!\left(\frac{\chi_E(Z_D)}{f_E}\right)
   =\frac{1}{\sigma(f_E)} .
\]
Here $Z_E$ is held fixed when applying $\sigma$ in the middle
equality. Thus the scalar is independent of the initial class of size one.

For arbitrary $\C$, let $W$ be a class of size one. Its canonical
lift $\widetilde W$ has size one. Inflate $E$ along the surjection
$K_0(U):K_0(\widetilde\C)\to K_0(\C)$ to obtain an irreducible
representation $\widetilde E$. The two lifts of each simple contribute
equally to its formal codegree, so $f_{\widetilde E}=2f_E$. The sign
of $[\varepsilon]$ on $\widetilde E$ is $+1$, whereas the representation
labeling $\widetilde W$ has sign $-1$. The spherical calculation uses
these as the testing representation and the class label, respectively.
Since
\[
 U\widetilde F(\sigma_{\mathrm{sph}}\widetilde W)
       \simeq F(\sigma_*W),
\]
the scalar of $[F(\sigma_*W)]$ on $E$ is
$f_{\widetilde E}/\sigma(f_{\widetilde E})=f_E/\sigma(f_E)$.
Taking $W=\one$ gives \eqref{eq:ratio-eigenvalue}. Irreducible
representations separate central elements, so all these underlying
objects have the same Grothendieck class and are isomorphic.

\smallskip\noindent
\emph{Positivity and determinant.}
Give the simple basis the orthonormal inner product. Rigidity makes
the left regular representation a $*$-representation for $[X]^*=[X^*]$.
After extending scalars to $\CC$, each irreducible representation
therefore admits a realization as a $*$-representation, and
\[
             (\dim E) f_E=\sum_X |\tr_E([X])|^2>0 .
\]
The same applies to $E^\sigma$, whose codegree is $\sigma(f_E)$.
Since $y_\sigma(\C)$ is central, its multiplication matrix commutes
with its transpose, multiplication by the dual element. A real
normal matrix with positive eigenvalues is symmetric positive definite.
Each eigenvalue in \eqref{eq:ratio-eigenvalue} is an algebraic integer.
Its successive $\sigma$-translates multiply to one around the orbit
of $f_E$, so it is a unit. The determinant on each connected block
is a positive rational integer and an algebraic unit, hence one.

\smallskip\noindent
\emph{Restriction.}
Write $\tau(x)$ for the coefficient of the unit. The trace
decomposition is $\tau=\sum_E\tr_E/f_E$. Indeed, the bases $[X]$
and $[X^*]$ are dual for $\tau$, so pairing with
$\sum_X\tr_E([X])[X^*]$ gives $\tr_E$. On a matrix block where
$\tau$ is $a$ times the ordinary trace, the element representing
that trace is $a^{-1}$ times the block identity and zero elsewhere.
This gives $a=1/f_E$.
For an irreducible $D$ of the Grothendieck algebra of $\D$ write
$a_{ED}=[E|_\D:D]$. Restriction of $\tau$ and linear independence
of characters give
\[
         \sum_E\frac{a_{ED}}{f_E}=\frac{1}{f_D}.
\]
Apply $\sigma$ to this identity, leaving the integers $a_{ED}$
fixed. For $x$ in the algebra of $\D$, use \eqref{eq:ratio-eigenvalue}
and $\tr_E(x)=\sum_D a_{ED}\tr_D(x)$ to obtain
\[
 \tau(y_\sigma(\C)x)=\sum_E\frac{\tr_E(x)}{\sigma(f_E)}
      =\sum_D\frac{\tr_D(x)}{\sigma(f_D)}
      =\tau(y_\sigma(\D)x).
\]
Testing against the dual basis of $\D$ proves \eqref{eq:ratio-restrict}.
\end{proof}

\subsection{Ratios below four}
We first determine the fusion rules of
$\K=\langle F(\sigma_*\one)\rangle$ when $1<\rho_\sigma<4$.
The tensor factor assertion will follow in Section~\ref{sec:fibonacci}.

\begin{proposition}\label{prop:ratio-path}
Suppose $1<q=\rho_\sigma<4$. Then $F(\sigma_*\one)\simeq\one\oplus Y$
for a self-dual simple $Y$. In a suitable ordering starting at the
unit, the matrix of multiplication by $\one\oplus Y$ on $K_0(\K)$
is tridiagonal with adjacent entries one. Its diagonal is either
\[
   (1,2,\ldots,2)\quad\text{of length }l\ge2,\qquad
       \text{or}\qquad (1,3,1).
\]
In the first case $q=q_{2l+1}$ and $K_0(\K)\simeq R_{2l+1}$ with $Y$
corresponding to label $2$. In the second case $q=q_{12}$ and
$\K$ has the fusion rules of the $E_6$ even part.
\end{proposition}
\begin{proof}
Use Frobenius--Perron dimensions throughout the proof.
Let $M$ be the multiplication matrix from
Proposition~\ref{prop:galois-matrix}. Its spectral radius is $q$
by the positive dimension vector. Both $M$ and $4I-M$ are positive
definite. The diagonal entries of $(M-2I)^2$ are therefore less
than four. It follows that the diagonal entries $a_v$ of $M$ lie in
$\{1,2,3\}$, its off-diagonal entries are zero or one, and the graph
of these off-diagonal entries satisfies
\begin{equation}\label{eq:degree-charge}
                        \deg(v)+(a_v-2)^2\le3 .
\end{equation}
The unit vertex has diagonal one since $\sigma_*\one$ has
multiplicity one. It has no invertible neighbor $g$, because right
tensoring by $g$ gives $M_{gg}=M_{\one\one}=1$, making the
principal minor on $\{\one,g\}$ singular. Two neighbors would
have dimensions summing to less than three. For any simple $X$,
$d_X^2$ is the spectral radius of the integral positive semidefinite
matrix $L_XL_X^{\mathsf t}$, so its conjugates lie in $[0,d_X^2]$.
By Lemma~\ref{lem:kronecker} the two smallest possible dimensions
of noninvertible simples are $\sqrt2$ and $\varphi=(1+\sqrt5)/2$. Since $\sqrt2+\varphi>3$,
both neighbors would have dimension $\sqrt2$, whereas $1+2\sqrt2$
has a negative conjugate. Since $q>1$ there is exactly one neighbor
$Y$. Symmetry gives $Y^*\simeq Y$,
and the unit component consists of the simples of $\K$, since it
records all constituents of powers of $\one\oplus Y$.
We henceforth restrict $M$ to this component. The dimension
vector on it is positive, with unit entry one.

\smallskip\noindent
\emph{Following the path from the unit.}
Start at the unique neighbor of the unit and continue while
the current diagonal is two and there is exactly one forward edge.
All earlier vertices have used up their incident edges, so this
initial segment is an induced path. At a vertex at distance $j\ge1$
with diagonal $a$, after eliminating its predecessors the pivots
of $M$ and $4I-M$ are respectively
\begin{equation}\label{eq:pivots}
                   a-1,\qquad 3-a+\frac{2}{2j+1}.
\end{equation}
Indeed the initial pivots are $1,3$, and each elimination subtracts
the reciprocal of the previous pivot from the next diagonal.
Both pivots must be positive. Thus the first diagonal different from
two after the root, if encountered before a branch, must be three.

Suppose the first departure from this path is a branch at distance
$j$. Its diagonal is two by \eqref{eq:degree-charge}. Both forward
neighbors have diagonal at least two by \eqref{eq:pivots} on each
extended path. They cannot be adjacent, since the resulting triangle
would have spectral radius at least four. Write $a,b$ for their
diagonals. Eliminating the two neighbors in this principal submatrix
requires
\[
       1>\frac1a+\frac1b,\qquad
       1+\frac{2}{2j+1}>\frac1{4-a}+\frac1{4-b}.
\]
The first inequality excludes $a=b=2$, the second excludes $a=b=3$,
and the mixed case requires $1+2/(2j+1)>3/2$. Hence $j=1$ and we
may order the neighbors $A,B$ so that $a=2,b=3$. With $d=d_Y=q-1$
the dimension equations give
\[
 d_A+d_B=d^2-d-1<5,\qquad
 d_A\ge\frac{d}{d-1}>\frac32,\qquad
 d_B\ge\frac{d}{d-2}>3 .
\]
Here $d>2$ by the equation at $B$. Any further neighbor contributes
at least $1/(d-1)>1/2$ or $1/(d-2)>1$ to the corresponding lower
bound, which is impossible. Thus $YA=Y+A$ and $YB=Y+2B$ in the
based ring. Since $[Y]$ is central, $(AY)B=A(YB)$ gives
$AB=2B-A$, a contradiction.

\smallskip\noindent
\emph{The first diagonal three.}
Suppose the first departure is a diagonal three at distance $j$.
If it ended the path, the product of the pivots of $M$ would be two,
contradicting the determinant of this block. There is exactly one
forward neighbor by \eqref{eq:degree-charge}. Its diagonal in $4I-M$
is at most three, so positivity of its pivot requires
$2/(2j+1)>1/3$. Hence $j=1$ or $2$. Put $d=d_Y=q-1$.

If $j=1$, the forward neighbor of $Y$ has dimension
\[
 d^2-2d-1=2\cos(4\pi/n),\qquad q=q_n
\]
by Theorem~\ref{thm:gal}. The dimension lies in $[1,2)$, so
applying Lemma~\ref{lem:kronecker} to its square gives
$2\cos(4\pi/n)=2\cos(\pi/k)$ for an integer $k\ge3$.
Since $n\ge5$, both angles lie in $(0,\pi)$, and $n=4k$.

The inverse automorphism determines the smallest conjugate of $q$.
Indeed, the class size $\rho_{\sigma^{-1}}=1/\sigma^{-1}(q)$ is
the largest of its conjugates by Theorem~\ref{thm:gal}, and all
conjugates of $q$ are positive. Thus
\[
               \sigma^{-1}(q)=\min_\alpha\alpha(q)=4-q .
\]
Here $\alpha$ runs over Galois automorphisms.
The last equality follows since $n/2-1$ is coprime to $n$ for
$4\mid n$, and is a primitive exponent closest to $n/2$.
It follows that $\sigma^{-2}(q)=q$. Over a period of $\Delta$ the
factors $q,\sigma(q),\ldots$ multiply to one. They alternate between
$q$ and $4-q$, so positivity gives $q(4-q)=1$.
Hence $q=2+\sqrt3=q_{12}$.
The neighbor is then invertible, say $g$. It is self-dual by the
rule $Y^2=\one+2Y+g$, and $gY=Y$ by rigidity. Thus $g^2=\one$
and the component has the asserted three vertices.

If $j=2$, the two pivots at this vertex are $2,2/5$. The next
diagonal must be one, with pivots $1/2,1/2$. A further diagonal
would have to be both greater and less than two. Hence the
component is a path with diagonal $(1,2,3,1)$. Denote the four
vertices in order by $\one,Y,A,T$. The last three dimension equations
give, with $h=d_T$,
\[
         d^2=1+d+dh,\qquad d^2h=d+2dh+h,\qquad d_A=dh .
\]
Eliminating $d^2h$ gives $h^2=1+h$, so $h=\varphi$ and
$d-1/d=1+h$. The path recursion expresses every vertex as a
polynomial in the self-dual $Y$, so all are self-dual. Removing
the unit from $T^2$ leaves dimension $h$. Since $d_A>d>1+h$
and the unit occurs only once, this forces $T^2=\one+T$.
By \eqref{eq:ratio-restrict} applied to $\langle T\rangle$,
the element $y_\sigma(\langle T\rangle)$ equals $[\one]$.
Thus $\sigma$ fixes $1+h^2$ and hence $h$. It must move $q$,
since $q>1$ and its translates have product one.
The two roots of $t^2-(1+h)t-1$ are $d$ and $-1/d$, so
$\sigma(d)=-1/d$. Again $\sigma^2(q)=q$ and telescoping forces
$q\sigma(q)=1$. But
\[
                q\sigma(q)=(1+d)(1-1/d)=1+h>1 .
\]
This excludes the last exceptional path.

\smallskip\noindent
\emph{The remaining path.}
For diagonal $(1,2,\ldots,2)$ of length $l$, put $n=2l+1$.
The positive vector with entries $\sin((2i+1)\pi/n)$,
$0\le i<l$, has eigenvalue $q_n$ by the sine addition formulas.
Subtracting the identity from $M$ gives exactly multiplication by
label $2$ on the even labels in $\SU_{n-2}$, by the path rule
for label $1$ \cite[\S1]{EMguide}. The recursion expresses each
basis element as a polynomial in this generator, so it determines
all products.
\end{proof}

\begin{proof}[Proof of the numerical assertions below four in Theorem~\ref{thm:ratios}]
It remains to realize the ratios. For odd $n\ge5$ put
$\zeta=\exp(2\pi i/n)$. The path dimension formula gives
\[
   \FP(\SU_{n-2})
    =\sum_{j=1}^{n-1}\frac{\sin^2(j\pi/n)}{\sin^2(\pi/n)}
    =\frac{2n}{(1-\zeta)(1-\zeta^{-1})}.
\]
Taking $\sigma(\zeta)=\zeta^2$ gives
$\rho_\sigma=(1+\zeta)(1+\zeta^{-1})=q_n$.
Thus every odd parameter occurs already in a modular category.
For the $E_6$ even part the three dimensions are $1,1,1+\sqrt3$
\cite[\S1]{EGnear}. The ratio
$(6+2\sqrt3)/(6-2\sqrt3)=2+\sqrt3$ realizes $q_{12}$.
No braided fusion category contains a subcategory with these
fusion rules. Its nonintegral simple dimension excludes symmetry,
and a nonsymmetric braided near-group category with group $C_2$
and positive multiplicity has multiplicity one
\cite[Proposition~1.4 and Theorem~1.5]{Thornton}.
\end{proof}

\subsection{The first ratio above four}\label{sec:ratio-above-four}
We first isolate the arithmetic input. In the notation of this paper
the cosine sequence in \cite[Proposition~4.1]{FI} is $1+q_n$.

\begin{lemma}\label{lem:class-unit-above-four}
Let $Z$ be a conjugacy class of a complex fusion category $\C$.
If $4<d_Z\le 1+q_{14}$ and $d_Z$ is an algebraic unit, then
$d_Z=(5+\sqrt{21})/2$.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:gal} and \cite[Corollary~8.54]{ENO},
$d_Z$ is a cyclotomic integer and is the largest of its conjugates,
all of which are positive. Apply \cite[Proposition~4.1, (4.1)]{FI}.
Eight candidates are $1+q_n$, $7\le n\le14$. Their norms, each
taken from the field generated by the entry, are
\begin{equation}\label{eq:cosine-norms}
\begin{array}{c|rrrrrrrr}
 n & 7&8&9&10&11&12&13&14\\ \hline
 N_{\QQ(q_n)/\QQ}(1+q_n)&13&7&17&11&89&6&233&29 .
\end{array}
\end{equation}
For a direct calculation, write $N_n$ for this norm, put
$\beta=(3+\sqrt5)/2$ and set $u_n=\beta^n+\beta^{-n}$.
Then $u_0=2$, $u_1=3$ and $u_n=3u_{n-1}-u_{n-2}$. Factoring
$3+z+z^{-1}=(\beta+z)(\beta+z^{-1})/\beta$ and grouping roots
of unity by order gives
\[
 u_n-2(-1)^n=\prod_{z^n=1}(3+z+z^{-1})
      =5\prod_{\substack{m\mid n\\m\ge3}}N_m^2 .
\]
Here $z=1$ contributes five, $z=-1$ contributes one when present,
and the other roots occur in inverse pairs. This gives the table
recursively. Two further candidates
are the largest roots of $T^3-8T^2+17T-5$ and $T^3-7T^2+12T-5$,
both of norm five. The remaining three are $(5+\sqrt b)/2$ for
$b=13,17,21$, of norms $3,2,1$, respectively.
\end{proof}

\begin{proposition}\label{prop:ring}
Let $\C$ be a complex fusion category and
$\sigma\in\operatorname{Gal}(\overline{\QQ}/\QQ)$.
If $4<\rho_\sigma\le 1+q_{14}$, then \eqref{eq:gap} holds and
$F(\sigma_*\one)\simeq\one\oplus Y$ for a self-dual simple $Y$.
The fusion subcategory $\K=\langle Y\rangle$ has the rules
\eqref{eq:ring}.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:gal}, $d_{\sigma_*\one}=\rho_\sigma$.
Its translates under $\sigma$ multiply to one over a period of
$\Delta$. Thus it is a unit and Lemma~\ref{lem:class-unit-above-four}
gives \eqref{eq:gap}. Put $\K=\langle F(\sigma_*\one)\rangle$.
By the restriction formula~\eqref{eq:ratio-restrict} of
Proposition~\ref{prop:galois-matrix}, $y_\sigma(\K)=y_\sigma(\C)$
under the inclusion of Grothendieck rings. Let $M$ be the matrix
of multiplication by $y_\sigma(\K)$ in the simple basis of $\K$.

\smallskip\noindent
\emph{The constituent of the translated unit.}
By Proposition~\ref{prop:galois-matrix}, $M$ is symmetric positive
definite of determinant one. Symmetry gives self-duality, so every
simple of $\K$ occurs in a power of $F(\sigma_*\one)$. Thus $M$ is
irreducible. Its Perron eigenvalue $\rho_\sigma$ is simple. Solving
for the eigenvector with unit coordinate one over $\QQ(\sqrt{21})$
puts all simple dimensions of $\K$ in this field.

The unit occurs once. No other invertible occurs, by
\eqref{eq:ratio-restrict} applied to the pointed subcategory,
whose dimension is an integer. Every noninvertible simple of $\K$
has dimension at least two. Indeed, write its dimension as
$(r+s\sqrt{21})/2$ with $r,s$ integers of the same parity.
The dimension bounds the modulus of its conjugate, since both are
eigenvalues of its fusion matrix. Thus $r,s\ge0$. If $s>0$ the
dimension is at least $(1+\sqrt{21})/2$, and otherwise it is an
integer. Since $\rho_\sigma-1<4$, the complement of the unit is
one self-dual simple $Y$.

\smallskip\noindent
\emph{The spectrum.}
Every formal codegree of $\K$ lies in $\QQ(\sqrt{21})$.
Indeed, if $\tau$ fixes $\FP(\K)$, then $y_\tau(\K)=[\one]$
since it contains the unit and has dimension one. The scalar
formula~\eqref{eq:ratio-eigenvalue} then shows that $\tau$ fixes
every formal codegree of $\K$. Hence these codegrees lie in
$\QQ(\FP(\K))\subseteq\QQ(\sqrt{21})$.

It follows from \eqref{eq:ratio-eigenvalue} that the eigenvalues
of $M$ are totally positive units in $\QQ(\sqrt{21})$. For such
a unit $u>1$ its conjugate is $u^{-1}$ and $u-u^{-1}$ is a
positive integral multiple of $\sqrt{21}$. But
$\rho_\sigma-\rho_\sigma^{-1}=\sqrt{21}$ and $u\le\rho_\sigma$
for every eigenvalue $u$. Thus the only eigenvalues different from
one are $\rho_\sigma$ and $\rho_\sigma^{-1}$, both simple since
the characteristic polynomial is rational.

\smallskip\noindent
\emph{Reconstruction.}
The matrix $N=M-\id$ of multiplication by $Y$ has rank two,
trace three and nonzero eigenvalues $(3\pm\sqrt{21})/2$.
Order the simples starting with $\one,Y$. The first two rows are
independent since the first is $(0,1,0,\ldots,0)$ and
the second starts with one.
Every other row starts with zero, hence is a multiple of the
first. Each multiple is a positive integer since tensoring two
nonzero objects gives a nonzero object. By symmetry and the trace,
\begin{equation}\label{eq:matrix}
 N=\begin{pmatrix}0&1&0\\1&3&v^{\mathsf T}\\0&v&0\end{pmatrix},
 \qquad 15=\tr(N^2)=9+2(1+v^{\mathsf T}v).
\end{equation}
Consequently $v$ has two entries, both one. Each remaining simple
$S$ satisfies $YS=Y$ by \eqref{eq:matrix}, so it is invertible.
Duality gives $SY=Y$ as well. Together with the unit these simples
form a group of order three.
The second column of \eqref{eq:matrix} gives the last rule in
\eqref{eq:ring}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ratios} above four]
By Proposition~\ref{prop:ring} it remains to realize the ratio and
to exclude a braiding. The Izumi--Xu category $\mathcal I_3$
has the rules \eqref{eq:ring}
\cite[\S4.2, pp.~323--325, Remark~4.11]{GJS}.
For any category $\K$ with these rules and any $\sigma$ sending
$\sqrt{21}$ to $-\sqrt{21}$, we have
\begin{equation}\label{eq:example}
 d_Y=\frac{3+\sqrt{21}}2,\qquad
 \FP(\K)=3+d_Y^2=\frac{21+3\sqrt{21}}2,\qquad
 \frac{\FP(\K)}{\sigma(\FP(\K))}=1+d_Y .
\end{equation}

Suppose that $\K$ admits a braiding. We apply the class formulas
to $\K$ itself, writing $F$ and $I$ for its forgetful functor and
right adjoint. The induction formula used in \eqref{eq:class-sums} gives
\begin{equation}\label{eq:ix-induction}
 FI(\one)\simeq\one^{\oplus4}\oplus g\oplus g^2\oplus Y^{\oplus3}.
\end{equation}
By Theorem~\ref{thm:class-index}, proved independently below, all
class multiplicities are one. Write $g^+$ for the lift of $g$ to
$\cZ(\K)$ given by the braiding. By the branching
formula~\eqref{eq:branching}, $g$ occurs in $F(Z)$ precisely when
$g^+Z\simeq Z$, equivalently when $g^2$ occurs in $F(Z)$. Hence \eqref{eq:ix-induction} gives a unique
class $Z$ with $d_Z=3+k d_Y$ for an integer $k\ge0$. All other
classes have size $1+j d_Y$ for some integer $j\ge0$.
Since $(1+d_Y)\sigma(d_Y)=-d_Y$, Theorem~\ref{thm:gal} and
\eqref{eq:example} give
\begin{equation}\label{eq:ix-obstruction}
 d_{\sigma_*Z}=(1+d_Y)\sigma(3+k d_Y)=3+(3-k)d_Y .
\end{equation}
Irrationality of $d_Y$ forces $\sigma_*Z=Z$, so
\eqref{eq:ix-obstruction} gives $2k=3$, a contradiction.
Any braiding of $\C$ would restrict to $\K$.
Example~\ref{ex:ix-extension} below establishes the nonsplitting assertion.
\end{proof}

\section{Tensor factors and the field criterion}\label{sec:fibonacci}

A class contains more information than its dimension.
We use its half-braiding first to find a complementary subcategory
and then to make the two factors commute coherently. This will
complete the proof of Theorem~\ref{thm:ratios} below four and prove
Theorem~\ref{thm:fib} for all classes of size $q_5$.

\subsection{The two sides of a path}
Fix an odd integer $n=2s+3\ge5$. In $R_n$ write $X_i$ for label $2i$,
$0\le i\le s$. The fusion rules of $\SU_{n-2}$ \cite[\S1]{EMguide} give
\begin{equation}\label{eq:odd-path}
\begin{aligned}
 X_1X_i &= X_{i-1}+X_i+X_{i+1} &&(1\le i<s),\\
 X_1X_s &= X_{s-1}+X_s,\qquad X_s^2=\one+X_1 .
\end{aligned}
\end{equation}
In particular $d_{X_s}=2\cos(\pi/n)$. Every $X_i$ is a polynomial
in $X_1$ and is self-dual. Each $X_i$ with $i>0$ generates the
whole ring as a based subring since $X_iX_i^*$ contains $X_1$.

\begin{lemma}\label{lem:odd-module}
Let $B$ be simple in a fusion category $\A$, with
$d_B=2\cos(\pi/n)$. Then $\langle BB^*\rangle$ has based ring $R_n$,
with $BB^*\simeq\one\oplus X_1$. The simples of $\A$ partition into
lists
\begin{equation}\label{eq:odd-lists}
                       V,\ X_1V,\ldots,X_sV,
\end{equation}
each consisting of pairwise nonisomorphic simples. The initial
objects $V$ are characterized by $[X_1V:V]=0$.
\end{lemma}
\begin{proof}
Use two copies of $\Irr\A$ as the even and odd vertices of a
bipartite graph, with incidence matrix $N_{U,W}=[BW:U]$.
The dimension vector on both sides is positive with eigenvalue
$d_B$ for the adjacency matrix, since $N^{\mathsf t}$ represents
multiplication by $B^*$. Thus every component is a Dynkin diagram
of Coxeter number $n$ \cite[Theorem 1.1.2 and Proposition 1.1.3]{GPgraph}.
Only $A_{n-1}$ has odd Coxeter number $n$. Each path has a unique
even endpoint.

On the even side $NN^{\mathsf t}$ is multiplication by $BB^*$.
Starting at the even endpoint it has adjacent entries one and
diagonal $(1,2,\ldots,2)$. The unit is an endpoint since
$[BB^*:\one]=1$. Its component on the even side consists of the
simples of $\langle BB^*\rangle$, since $BB^*$ is self-dual.
Subtracting the identity gives multiplication by $X_1$, the
nonunit summand of $BB^*$. This matrix agrees with the one in
$R_n$, and the recursion in \eqref{eq:odd-path} therefore identifies
the based rings. For any even endpoint $V$, the first two even
vertices are $V$ and $X_1V$. Inductively, the sum over two-step walks from
$X_iV$, after subtracting $X_{i-1}V$ and two copies of $X_iV$,
gives $X_{i+1}V$ for $1\le i<s$. Finally, only the even endpoint
has diagonal one in $NN^{\mathsf t}$, giving the claimed test.
\end{proof}

\subsection{Splitting off a factor}
\begin{proposition}\label{prop:odd-split}
Suppose a class $Z$ satisfies $F(Z)\simeq\one\oplus X_1$, where
$\K=\langle X_1\rangle$ has based ring $R_n$ with $X_1$ as in
\eqref{eq:odd-path}. Then $\K$ is a tensor factor of $\C$.
\end{proposition}
\begin{proof}
\emph{Constructing the complement.}
Write $\gamma$ for the half-braiding of $Z$. The element $[X_1]$
is central in $K_0(\C)$, so every $[X_i]$ is central by the recursion.
Apply Lemma~\ref{lem:odd-module} to $X_s$ in $\C$.
The initial objects $V$ of \eqref{eq:odd-lists} are closed under
duality, since $[X_1V^*:V^*]=[VX_1:V]=0$.

Say that $W$ preserves the unit summand if
$\gamma_W:(\one\oplus X_1)W\to W(\one\oplus X_1)$ carries
$\one W$ onto $W\one$. This condition is closed under sums and
summands by naturality and under products by the half-braiding
identity. Every initial $V$ preserves the unit summand because
$X_1V\simeq VX_1$ is simple and distinct from $V$.
If some $X_iV$ with $i>0$ preserved it, so would $X_i$, a summand
of $(X_iV)V^*$ with $V^*$ initial. The powers of $X_i$ contain
every simple of $\K$. Thus every simple in \eqref{eq:odd-lists}
would preserve the unit summand. The restricted maps on $\one W$
would then satisfy the half-braiding axioms and define a proper
nonzero central subobject of $Z$, contradicting simplicity.
Consequently the preserving objects are precisely the sums of initial
objects. They form a full fusion subcategory $\D$.

At this point multiplication identifies the based ring of $\C$ with
$K_0(\K)\otimes_\ZZ K_0(\D)$ by \eqref{eq:odd-lists} and centrality
of the $[X_i]$. In the terminology of \cite{ENOTwisted}, $\C$ is a
twisted Deligne product. To construct a tensor equivalence it remains
to make the commutation between the two factors coherent.

\smallskip\noindent
\emph{Lifting the endpoint.}
Let $U:\cZ_\D(\C)\to\C$ be the forgetful tensor functor from the
relative center. The relative center is a fusion category by
\cite[\S2.2, Remark~2.4(i)]{GNN}. We write its half-braidings in the
direction $U(H)V\to VU(H)$ for $V\in\D$.

The summand $X_s$ occurs once in $(\one\oplus X_1)^s$, since
the only walk reaching the last vertex in $s$ steps moves forward
at every step. Write $p$ for the isotypic projector onto that summand.
For $V$ simple in $\D$ the objects $X_iV\simeq VX_i$ are pairwise
distinct simples. Hence the half-braiding $\gamma^{[s]}$ of $Z^{\tens s}$
satisfies
\[
       \gamma^{[s]}_V(p\tens\id_V)
              =(\id_V\tens p)\gamma^{[s]}_V .
\]
By additivity and naturality this holds for every $V\in\D$.
Thus $p$ is an idempotent in the relative center. Its image $B$
has $U(B)\simeq X_s$, so it is simple and
$d_B=d_{X_s}=2\cos(\pi/n)$.

\smallskip\noindent
\emph{Constructing the tensor functor.}
We use $\mathcal L=\langle BB^*\rangle$ in the relative center.
This avoids assuming that $B$ itself satisfies the fusion rules
of its image. By Lemma~\ref{lem:odd-module}, the simples
$A_0,\ldots,A_s$ of $\mathcal L$ satisfy \eqref{eq:odd-path} and
$BB^*\simeq\one\oplus A_1$. Since $U(BB^*)\simeq\one\oplus X_1$,
we get $U(A_1)\simeq X_1$. Cancellation in the recursion gives
$U(A_i)\simeq X_i$ successively. Thus $U$ maps the simples of
$\mathcal L$ bijectively to those of $\K$ and restricts to a tensor
equivalence $\mathcal L\to\K$.

For $H\in\mathcal L$ and $V\in\D$, denote the relative
half-braiding by $\beta_{H,V}:U(H)V\to VU(H)$. Multiplication
$\mathcal L\bo\D\to\C$ has tensor constraint
\[
 U(H)V U(H')V'
 \xrightarrow{\ \id\tens\beta_{H',V}^{-1}\tens\id\ }
 U(H)U(H')VV'\xrightarrow{\ \sim\ } U(HH')VV' .
\]
Expand the crossings of $VV'$ with $U(H'')$ and of $V$ with
$U(H'H'')$ using the two half-braiding identities. Both routes
in the associativity diagram move $V$ past $U(H')$ and $V'$ past
$U(H'')$, then move $V$ past $U(H'')$. The first two crossings
are disjoint and can be made in either order. The unit identity
follows from the half-braiding at $\one$. By \eqref{eq:odd-lists}
the functor sends simples bijectively to simples, hence is a tensor
equivalence. Transport along $U|_{\mathcal L}$ identifies the first
factor with the given inclusion of $\K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ratios} for odd parameters]
For $\rho_\sigma=q_n$ with $n\ge5$ odd,
Proposition~\ref{prop:ratio-path} supplies precisely the class
required by Proposition~\ref{prop:odd-split}.
\end{proof}

We can also specify the automorphism on the dimension field of the factor.
For odd $n\ge5$ and $\zeta=\exp(2\pi i/n)$,
\begin{equation}\label{eq:factor-criterion}
 \rho_\sigma=q_n
 \quad\Longleftrightarrow\quad
 \begin{gathered}
 \C\simeq\K\bo\D,\qquad K_0(\K)\simeq R_n\ \text{as based rings},\\
 \sigma(\zeta)=\zeta^{\pm2},\qquad
 \sigma(\FP(\D))=\FP(\D)
 \end{gathered}
\end{equation}
for some such factorization. Indeed, in the forward direction take
the factor just constructed. Equation~\eqref{eq:ratio-restrict}
gives $\FP(\K)/\sigma(\FP(\K))=q_n$ since $y_\sigma(\C)$ is supported
on $\K$. Thus $\sigma$ fixes $\FP(\D)$. The even labels contribute
half the dimension of $\SU_{n-2}$ by pairing $j$ with $n-j$ in the
sine sum, so $\FP(\K)=n/((1-\zeta)(1-\zeta^{-1}))$.
For $\sigma(\zeta)=\zeta^a$ the ratio for $\K$ is
$\sin^2(a\pi/n)/\sin^2(\pi/n)$. This equals $q_n$ precisely for
$a\equiv\pm2\bmod n$, proving both directions.

\subsection{All Fibonacci classes}
Put $\varphi=(1+\sqrt5)/2$. We now treat every class of size
$q_5$, including those outside the orbit of the unit. For a related
observation on objects of dimension $\varphi$ in the unitarizable
setting, see \cite[proof of Theorem~3.1, (3.1)]{EMphi}.

\begin{proof}[Proof of Theorem~\ref{thm:fib}]
Let $2<d_Z<3$. By Theorem~\ref{thm:gal}, $d_Z=q_5=1+\varphi$.
Removing a single copy of $\one$ from $F(Z)$ leaves dimension
$\varphi<2$, so the remainder is a simple $Y$. Apply
Lemma~\ref{lem:odd-module} to $Y$ at $n=5$.
We obtain $YY^*\simeq\one\oplus X_1$ with
$X_1^2\simeq\one\oplus X_1$, and all lists are pairs $V,X_1V$.
Since $[Y]$ is central, $Y^*Y\simeq YY^*$, and
\[
   \dim_{\CC}\End(YV)=[Y^*YV:V]=1
\]
for each initial $V$. Hence $YV\simeq VY$ is simple of dimension
$\varphi d_V>d_V$, so $V$ preserves the unit summand of $F(Z)$.
If $X_1$ preserved it, then all simples would, contradicting
simplicity of $Z$ as in Proposition~\ref{prop:odd-split}.
Consequently the half-braiding at $X_1$ has a nonzero component
from $X_1$ to $X_1Y$. By rigidity $Y$ occurs in
$X_1^*X_1\simeq\one\oplus X_1$, so $Y\simeq X_1$.
Proposition~\ref{prop:odd-split} now gives the required factor.

Conversely a category $\mathcal F$ with Fibonacci fusion rules has exactly one
nonunit class, of multiplicity one and size
$\FP(\mathcal F)-1=\varphi^2$, by \eqref{eq:class-sums}.
Its product with the unit of $\cZ(\D)$ is a class of
$\mathcal F\bo\D$ of the same size. Indeed a central endomorphism
of this product is already scalar by restriction to the first factor,
and the underlying object contains the unit.
\end{proof}

Proposition~\ref{prop:galois-matrix} counts the classes of size $q_5$
when $q_5$ occurs as a Galois ratio. The next formula also covers
categories where $q_5$ occurs only as a class size.

\begin{corollary}\label{cor:fib-count}
Let $r_5^\bo(\C)$ count the distinct full replete fusion subcategories
$\mathcal F\subseteq\C$ with Fibonacci fusion rules for which there
are a fusion category $\D$ and a tensor equivalence
$\mathcal F\bo\D\to\C$ restricting to the given inclusion up to
tensor isomorphism. Each $\mathcal F$ is counted once, independently
of the complement. Then
\begin{equation}\label{eq:fib-count}
           \#\{Z\text{ a class of }\C\mid d_Z=q_5\}
                      =r_5^\bo(\C)\,|U(\C)_{\rm ab}|.
\end{equation}
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:fib} each class on the left determines the
factor $\langle F(Z)\rangle$. Fix one such factor and a decomposition
$\C\simeq\mathcal F\bo\D$. The center of the product is
$\cZ(\mathcal F)\bo\cZ(\D)$ compatibly with the forgetful functors.
Indeed, the functor given by product half-braidings is fully faithful.
On the Hom space between external products, testing the intertwiner
condition against $X\bo\one$ restricts the first Hom factor to
central morphisms. Testing against $\one\bo Y$ does the same for the
second factor. The half-braiding identity makes these tests sufficient.
The image has the dimension of the whole center by
\cite[Proposition~8.12]{ENO}, proving the equivalence. Adjunction now
identifies classes with pairs of classes.

For $F(Z)\simeq(\one\oplus T)\bo\one$ the first class is the unique
nonunit class of $\mathcal F$. The second is supported on $\one$,
with just one copy since $m_Z=1$. Its half-braidings are exactly
the tensor automorphisms of $\id_\D$. They are distinct up to
isomorphism since the unit is simple. A tensor automorphism of the
identity on a product is determined by the two restrictions, and
every pair extends. Its scalar $a$ on $T$ satisfies $a^2=1$ and
$a^2=a$. The Fibonacci factor therefore contributes no choices.
The number for each fixed factor is
$|\Hom(U(\C),\CC^\times)|=|U(\C)_{\rm ab}|$
by \cite[Proposition 2.3(iii)]{DGNO}.
\end{proof}

For example $\mathcal F\bo\Vect_{S_3}$ has one Fibonacci factor,
since the Fibonacci relation forces the group degree to be trivial.
There are two classes of size $q_5$, from the trivial and sign
characters of $S_3$. The requirement that the subcategory be a
tensor factor matters. In $(\mathcal F\bo\mathcal F)\rtimes C_2$,
where the involution exchanges the factors, every Fibonacci
generator again has neutral degree. The only possibilities are the
two original generators, which conjugation by the involution
interchanges. Neither is central in the Grothendieck ring, whereas
a Fibonacci tensor factor has central generator. Thus neither
subcategory is a tensor factor.

\subsection{Which ratios occur for a fixed category?}\label{sec:fields}
Theorem~\ref{thm:ratios} describes the possible ratios as the category
varies. For a given $\C$ we can decide whether a particular ratio occurs
using $\Delta$ alone. No factorization of $\C$ need be known in advance.

For odd $n\ge5$ put $h_n=n/(4-q_n)$ and let $\tau_n$ be the
automorphism of $L_n=\QQ(q_n)$ induced by $\zeta_n\mapsto\zeta_n^2$,
where $\zeta_n=\exp(2\pi i/n)$. For $n=12$ put
$h_{12}=6+2\sqrt3$ and let $\tau_{12}$ be the nonidentity automorphism
of $L_{12}=\QQ(\sqrt3)$. In both cases $h_n/\tau_n(h_n)=q_n$.
When the ratio occurs, $h_n$ is the Frobenius--Perron dimension of
the subcategory in Theorem~\ref{thm:ratios}.

\begin{corollary}\label{cor:field-test}
Let $n\ge5$ be odd or $n=12$. Then
\begin{equation}\label{eq:field-test}
 \rho_\sigma=q_n\ \text{for some }\sigma
 \quad\Longleftrightarrow\quad
 \tau_n\ \text{fixes }L_n\cap\QQ(\Delta/h_n)\ \text{pointwise}.
\end{equation}
If these conditions hold, $\C$ has a unique fusion subcategory $\K$
of Frobenius--Perron dimension $h_n$. For every $\sigma$ realizing
$q_n$ and every fusion subcategory $\A\subseteq\C$,
\[
 \frac{\FP(\A)}{\sigma(\FP(\A))}
   =\begin{cases}
      q_n & \text{if }\K\subseteq\A,\\
      1   & \text{otherwise}.
    \end{cases}
\]
\end{corollary}
\begin{proof}
Suppose $\rho_\sigma=q_n$. For odd $n$, \eqref{eq:factor-criterion}
gives $\sigma|_{L_n}=\tau_n$. For $n=12$ the same conclusion follows
because $\sigma$ cannot fix $q_{12}$, as the product of its successive
translates around the orbit of $\Delta$ is one. In either case
$\sigma$ fixes $\Delta/h_n$, proving necessity.

Conversely, put $B=\QQ(\Delta/h_n)$. Since $L_n/\QQ$ is Galois,
$BL_n/B$ is Galois. Restriction embeds $\operatorname{Gal}(BL_n/B)$
in $\operatorname{Gal}(L_n/\QQ)$ with fixed field $L_n\cap B$
in $L_n$. Its image is therefore $\operatorname{Gal}(L_n/(L_n\cap B))$.
Under the stated condition $\tau_n$ extends to an automorphism of
$BL_n$ fixing $B$, and then to an automorphism $\sigma$ of
$\overline{\QQ}$. Hence $\rho_\sigma=h_n/\tau_n(h_n)=q_n$.

For any realizing $\sigma$, Proposition~\ref{prop:ratio-path}
gives $y_\sigma(\C)=[\one]+[Y]$ with $Y$ simple and
$\K=\langle Y\rangle$ of dimension $h_n$. By \eqref{eq:ratio-restrict},
$y_\sigma(\A)$ is the projection of this sum. It keeps $[Y]$
exactly when $\K\subseteq\A$. Taking Frobenius--Perron dimensions
gives the displayed formula. If $\FP(\A)=h_n$, its ratio must be
$h_n/\tau_n(h_n)=q_n$. Then $\K\subseteq\A$, and equality of
dimensions gives $\A=\K$. In particular $\K$ is independent of
the choice of $\sigma$ realizing $q_n$.
\end{proof}

In particular $h_5=(5+\sqrt5)/2$, so equality in \eqref{eq:sharp-gap}
is attained for some $\sigma$ precisely when
\[
                    \sqrt5\notin\QQ(\Delta/h_5).
\]
In that case the Fibonacci factor supplied by Theorem~\ref{thm:ratios}
is the only Fibonacci subcategory. Corollary~\ref{cor:fib-count}
therefore gives exactly $|U(\C)_{\rm ab}|$ classes of size $q_5$.
For a given decomposition $\C\simeq\mathcal F\bo\D$ with Fibonacci
factor $\mathcal F$, the test reads $\sqrt5\notin\QQ(\FP(\D))$.
At $n=7$ the automorphism $\tau_7$ is nontrivial and $L_7$ has
prime degree three, so the test is
$L_7\cap\QQ(\Delta/h_7)=\QQ$. At $n=12$ it is
$\sqrt3\notin\QQ(\Delta/h_{12})$.

Even a unique Fibonacci factor need not give equality. In
$\mathcal F\bo\SU_8$, where $T$ is the nonunit simple of $\mathcal F$, the least noninvertible dimension in the
second factor is $2\cos(\pi/10)>\varphi$. A Fibonacci generator
must therefore be $T\bo g$ with $g$ invertible, and its square
forces $g=\one$. Yet the sine formula gives $\FP(\SU_8)=20q_5$.
The nontrivial automorphism of $\QQ(\sqrt5)$ sends $q_5$ to
$q_5^{-1}$, so the only ratio above one is $q_5^3$.

The argument for $n=12$ in Corollary~\ref{cor:field-test} also
applies to the first ratio above four, with the dimension from
\eqref{eq:example}.

\begin{corollary}\label{cor:field-above-four}
Let $\C$ be a complex fusion category. Then
\begin{equation}\label{eq:field-above-four}
 \rho_\sigma=\frac{5+\sqrt{21}}2\ \text{for some }\sigma
 \quad\Longleftrightarrow\quad
 \sqrt{21}\notin\QQ\!\left(\frac{2\Delta}{21+3\sqrt{21}}\right).
\end{equation}
If these conditions hold, $\C$ has a unique fusion subcategory $\K$
of Frobenius--Perron dimension $(21+3\sqrt{21})/2$. It has the
fusion rules \eqref{eq:ring}. For every $\sigma$ realizing this
ratio and every fusion subcategory $\A\subseteq\C$,
\begin{equation}\label{eq:restrict-above-four}
 \frac{\FP(\A)}{\sigma(\FP(\A))}
  =\begin{cases}
     (5+\sqrt{21})/2 & \text{if }\K\subseteq\A,\\
     1 & \text{otherwise}.
    \end{cases}
\end{equation}
\end{corollary}
\begin{proof}
A realizing $\sigma$ must move $\sqrt{21}$, since otherwise
every factor in the telescoping product of the translates of
$\rho_\sigma$ would equal the same number greater than one.
By \eqref{eq:example}, $\sigma$ fixes $2\Delta/(21+3\sqrt{21})$.
Conversely, if the right hand side of \eqref{eq:field-above-four}
holds, adjoining $\sqrt{21}$ to the indicated field gives a quadratic
extension. Extend its nonidentity automorphism to $\overline{\QQ}$.
The last equality in \eqref{eq:example} gives the required ratio.

By Proposition~\ref{prop:ring}, $y_\sigma(\C)=[\one]+[Y]$ with
$\K=\langle Y\rangle$. Projection to $\A$ keeps $[Y]$ exactly when
$\K\subseteq\A$, proving \eqref{eq:restrict-above-four} by
\eqref{eq:ratio-restrict}. If $\FP(\A)=(21+3\sqrt{21})/2$,
its ratio is $(5+\sqrt{21})/2$ by \eqref{eq:example}.
Hence $\K\subseteq\A$ and equality of dimensions gives $\K=\A$.
\end{proof}

\begin{example}[The near-group subcategory need not split]\label{ex:ix-extension}
Take a faithful $C_2$-extension
$\C=\mathcal I_3\oplus\mathcal M_3$ of the Izumi--Xu category
as in \cite[\S4.2, Theorem~4.9 and the discussion preceding
Remark~4.11]{GJS}. The two components have equal Frobenius--Perron
dimension \cite[Proposition~8.20]{ENO}. Thus $\Delta=2\FP(\mathcal I_3)$,
and any $\sigma$ moving $\sqrt{21}$ gives the ratio \eqref{eq:gap}
by \eqref{eq:example}. Corollary~\ref{cor:field-above-four}
identifies $\K$ with the neutral component $\mathcal I_3$.

The odd simples are $a,b,gb,g^2b$. In the notation of \eqref{eq:ring},
their module rules \cite[\S4.2, p.~323]{GJS} give
\[
 Ya\simeq\bigoplus_{i=0}^2 g^i b,\qquad
 Y(g^j b)\simeq a\oplus\bigoplus_{i=0}^2 g^i b
 \quad(0\le j\le2).
\]
Tensoring $Y$ by an invertible object preserves simplicity, so none
of the odd simples is invertible. Hence $\C$ has exactly three
invertible simples. A decomposition $\C\simeq\mathcal I_3\bo\D$
would give $\FP(\D)=2$. Such a category has two invertible simples,
so the product would have six.
\end{example}

\section{Two coset descriptions in a braided category}\label{sec:classes}
Until the end of Section~\ref{sec:bounds}, let $\C$ be a braided
fusion category with braiding $c$. Write $\E=\cZ_2(\C)$ for its
M\"uger center, and $\mathcal L'$ for the centralizer of a fusion
subcategory $\mathcal L$ in $\C$. Let $G(\mathcal L)$ be the group
of isomorphism classes of invertible objects of $\mathcal L$.

There are two actions to consider. The action of $\E$ on $\C$
partitions the simples of $\C$ into cosets, each of which determines
a conjugacy class. The action of $\C$ on its Drinfeld center through
the braiding accounts for \emph{all} the conjugacy classes. We will
relate the two actions by using the inverse braiding to lift a simple
object of $\C$ to the center.

\subsection{Cosets of the M\"uger center}
For an object $V$ of $\C$, denote its full $\E$-isotypic part by $V_\E$.
By \eqref{eq:coset} the index of the right coset of a simple $X$ is
\begin{equation}\label{eq:transparent-index}
 q_X=\frac{\FP(\E X)}{\FP(\E)}
      =\frac{d_X^2}{\FP((XX^*)_\E)} .
\end{equation}
Theorem~\ref{thm:component-gap} and its proof show that $q_X$
is an algebraic integer with all conjugates in $(0,q_X]$ and satisfies
the Jones restriction \eqref{eq:jones-values}. In particular
\begin{equation}\label{eq:one-coset}
 q_X=1\quad\Longleftrightarrow\quad XX^*\in\E
       \quad\Longleftrightarrow\quad X\in(\C_{\rm ad})'.
\end{equation}
Indeed, the first equivalence follows from positivity in
\eqref{eq:transparent-index}, and the second is
\cite[Proposition 3.25]{DGNO} applied to $\C$.

If $\E$ is pointed, then
$[XX^*:g]=[gX:X]$ for $g\in G(\E)$, so the denominator in
\eqref{eq:transparent-index} is the order of the stabilizer of $X$
in $G(\E)$. In particular $q_X=d_X^2$ when $\C$ is nondegenerate
or slightly degenerate. In the latter case the nontrivial simple
of $\E\simeq\mathrm{sVec}$ is a transparent fermion and acts
freely on the simple classes \cite[Lemma 3.28]{DGNO}.

Suppose $\C$ is pseudo-unitary with its canonical spherical structure.
In the notation of \cite[\S4]{BurPrem}, the normalized $S$-column
of $X$ determines a class label $M(X)$. Two labels coincide exactly
when the corresponding simples lie in the same $\E$-coset, and
$q_X=\FP(\C^{M(X)})$ by \cite[Theorem 4.10 and Corollary 4.19]{BurPrem}.
The construction below works without a spherical structure.

\subsection{Cosets in the Drinfeld center}
Use the two fully faithful tensor functors
\[
       X\longmapsto X^+=(X,c_{X,-}),\qquad
       X\longmapsto X^-=(X,c_{-,X}^{-1})
\]
with images $\C^+$ and $\C^-$ in $\cZ(\C)$. We let $\C$ act by
$U\cdot W=U^+W$.

The class--coset bijection below also follows from the coalgebra
description of Liu and Zhu \cite[Theorem~3.4 and Proposition~4.4]{LZ}.
Their equivalence with comodules over a coalgebra $B$ in $\C$
preserves the underlying object, so $I(\one)$ corresponds to the
cofree comodule $B\tens\one\simeq B$. Their decomposition has one
indecomposable module category for each simple comodule summand of
$B$. The right action in that description and our left action have
the same components by the braiding of the center. We give a direct
argument that also computes the branching multiplicities and the indices.

\begin{theorem}\label{thm:class-index}
The assignment $Z\mapsto\M_Z=\C^+Z$ gives a bijection from the
conjugacy classes of $\C$ to the right $\C^+$-cosets in $\cZ(\C)$.
All multiplicities $m_Z$ are one. For the action by the positive
lift we have
\begin{equation}\label{eq:class-index}
   \underline{\End}_\C(Z)\simeq F(Z)\in\C_{\rm ad},\qquad
                   d_Z=\frac{\FP(\M_Z)}{\Delta},
\end{equation}
where the isomorphism is one of objects of $\C$.

For each simple $X$ of $\C$ there is a unique common simple
constituent $Z(X)$ of $I(\one)$ and $X^+(X^*)^-$. It satisfies
\[
            d_{Z(X)}=q_X,\qquad F(Z(X))\text{ is a summand of }XX^* .
\]
The fibers of $X\mapsto Z(X)$ are the $\E$-cosets on simple classes.
\end{theorem}
\begin{proof}
\emph{Counting components.}
A central object $(V,\gamma)$ centralizes $X^-$ if and only if
$c_{V,X}^{-1}\gamma_X=\id_{VX}$. Imposing this for all $X$ identifies
the centralizer of $\C^-$ in $\cZ(\C)$ with $\C^+$. The center
$\cZ(\C)$ is nondegenerate. The component count for a subcategory
and its centralizer in a nondegenerate category
\cite[Corollaries~3.6 and~3.9]{DGNO} therefore gives
$\operatorname{rank}\C^-=\operatorname{rank}\C$ components for
the action of $\C^+$.

Every simple $W$ of the center occurs in $I(U)$ for any simple
constituent $U$ of $F(W)$. The projection formula
$I(U)\simeq U^+I(\one)$ follows from the natural isomorphisms
\[
\begin{aligned}
 \Hom_{\cZ(\C)}(W,U^+I(\one))
    &\simeq \Hom_{\cZ(\C)}((U^*)^+W,I(\one))\\
    &\simeq \Hom_\C(U^*F(W),\one)
     \simeq \Hom_\C(F(W),U).
\end{aligned}
\]
Thus each component contains a constituent of $I(\one)$. Since
$\sum_Z m_Z^2=\operatorname{rank}\C$ by \eqref{eq:class-sums},
each component contains exactly one such constituent, of multiplicity one.

\smallskip\noindent
\emph{The branching formula.}
Let $W$ be simple in $\M_Z$. Only the summand $X^+ Z$ of
$X^+I(\one)$ can contribute to the multiplicity of $W$. Thus
for $X\in\Irr\C$ we have
\begin{equation}\label{eq:branching}
       [X^+ Z:W]=[I(X):W]=[F(W):X] .
\end{equation}
At $W=Z$ the left side is the multiplicity of $X$ in
$\underline{\End}_\C(Z)$. This proves the object isomorphism in
\eqref{eq:class-index}. It also gives the diagonal multiplicities
of \cite[Proposition~2.2]{BurIM} without assuming pseudo-unitarity.
Moreover, $F(Z)$ is a summand of
$FI(\one)\simeq\bigoplus_{U\in\Irr\C}UU^*$, so it belongs to
$\C_{\rm ad}$.

By rigidity, the multiplicity of $X^+$ in $ZZ^*$ is $[X^+Z:Z]$.
Consequently $(ZZ^*)_{\C^+}\simeq F(Z)^+$. Applying \eqref{eq:coset}
in $\cZ(\C)$ at $Z$ now gives
\[
          \frac{\FP(\M_Z)}{\Delta}
            =\frac{d_Z^2}{\FP(F(Z))}=d_Z .
\]

\smallskip\noindent
\emph{The classes detected by the braiding.}
Let $Z(X)$ be the unique class in the component of $(X^*)^-$.
Rigidity and \eqref{eq:branching} give
\[
 [X^+(X^*)^-:Z(X)]
     =[(X^*)^+ Z(X):(X^*)^-]=[X^*:X^*]=1 .
\]
All constituents of the product are in this component, so no
other class occurs. Forgetting gives the asserted summand of $XX^*$.

For a simple $V$, any isomorphism $V^+\simeq V^-$ must be scalar
on the underlying object. Such an isomorphism exists precisely
when $V$ is transparent. Thus the $\C^+$-part of $(X^*)^-X^-$
is the lift of $(X^*X)_\E$. Computing the index of $\M_{Z(X)}$
at $(X^*)^-$ instead of $Z(X)$ gives
\[
 d_{Z(X)}
  =\frac{\FP(\M_{Z(X)})}{\Delta}
  =\frac{d_X^2}{\FP((X^*X)_\E)}=q_X ,
\]
where the last equality uses the braiding. Finally, $(X^*)^-$
and $(Y^*)^-$ lie in the same $\C^+$-coset if and only if
$(X^*)^-Y^-$ has a constituent in $\C^+$. This is equivalent to
$X^*Y$ having a transparent constituent, or to $Y\in\E X$ by
rigidity and the braiding.
\end{proof}

For comparison with the $S$-column description, suppose $\C$ is
spherical and let $S^\C$ denote the trace of the double braiding.
In the parametrization of Section~\ref{sec:galois}, write $Z(X)=Z_E$.
Then the character $E$ of the commutative fusion ring satisfies
\[
 E([U])=\chi_E(U^+)
       =\frac{S_{U^+,Z(X)}}{\dim Z(X)}
       =\frac{S^\C_{U,X}}{\dim X}
       \qquad(U\in\Irr\C).
\]
Indeed, the double braiding of $U^+$ with $X^+(X^*)^-$ is its
double braiding with $X^+$ tensored with the identity of $(X^*)^-$,
since $U^+$ centralizes $(X^*)^-$. Taking the partial trace over
$U^+$ gives the scalar $S^\C_{U,X}/\dim X$ on the entire product,
by simplicity of $X^+$ and compatibility of the traces with $F$.
By naturality the same scalar acts on $Z(X)$. Taking the remaining
trace gives the last equality.

When $\C$ is symmetric, there is just one $\E$-coset and $Z(X)=\one$
for every $X$, although there are $\operatorname{rank}\C$ classes.
When $\C$ is nondegenerate, the $\E$-cosets are singletons, so every
class occurs as a $Z(X)$.

\subsection{Restriction of a class}
The index formula can now be applied a second time. We keep the
class $Z$ fixed and restrict the $\C$-action on $\M_Z$ to a fusion
subcategory $\D\subseteq\C$. The denominator of the new index
records the constituents of $F(Z)$ that lie in $\D$.

\begin{lemma}\label{lem:restrict-class}
For every fusion subcategory $\D\subseteq\C$ the number
\[
                    \frac{d_Z}{\FP(F(Z)_\D)}
\]
is an algebraic integer which is either one or at least two and
satisfies \eqref{eq:jones-values}. If $d_Z<4$, either
$F(Z)_\D\simeq\one$ or $F(Z)\in\D$.
\end{lemma}
\begin{proof}
By \eqref{eq:class-index} the internal end of $Z$ is $F(Z)$.
The displayed quotient is therefore the index \eqref{eq:component-fp}
of the component of $Z$ for the restricted action. This proves
the first assertion. Since $[F(Z):\one]=m_Z=1$, any additional
summand in $F(Z)_\D$ makes the denominator at least two.
If $d_Z<4$ the ratio is then less than two, hence one. Positivity
forces $F(Z)_\D=F(Z)$.
\end{proof}

\begin{corollary}\label{cor:prime-class}
In a weakly integral braided fusion category $\FP(F(Z)_\D)$ divides
$d_Z$ in $\ZZ$. If $d_Z$ is prime, each nonunit simple constituent
of $F(Z)$ generates $\langle F(Z)\rangle$.
\end{corollary}
\begin{proof}
Both dimensions are integers by \eqref{eq:class-index} and
integrality of $\C_{\rm ad}$ \cite[Proposition 8.27]{ENO}. Their
quotient is a rational algebraic integer by Lemma~\ref{lem:restrict-class}.
If $d_Z$ is prime, take $\D$ generated by any nonunit constituent.
The divisor exceeds one, hence equals $d_Z$, so $F(Z)$ lies in $\D$.
\end{proof}

Here the divisor can differ from the class size obtained by restricting
a character of the fusion ring as in \cite[Theorem 2.6]{BurIM}.
For example, take the class of the $3$-cycles in $\Rep(S_3)$ and
$\D=\langle\operatorname{sgn}\rangle$. Conjugation permutes the two
$3$-cycles through the sign quotient, so
$F(Z)_\D=F(Z)\simeq\one\oplus\operatorname{sgn}$. The character given
by evaluation at a $3$-cycle restricts to evaluation at the identity
of $C_2$, whose class has size one.

\begin{proposition}\label{prop:small-shape}
Suppose $d_Z<4$. Then exactly one of the following holds.
\begin{enumerate}
\item $F(Z)\simeq\bigoplus_{g\in H}g$ for a subgroup
$H\le G(\C_{\rm ad})$ of order $1,2$ or $3$.
\item $F(Z)\simeq\one\oplus Y$ for a self-dual noninvertible simple
$Y\in\C_{\rm ad}$ with $[Y^2:Y]\ge1$ and $d_Y\ge(1+\sqrt5)/2$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $g\in G(\C)$, \eqref{eq:branching} gives $[F(Z):g]=[g^+Z:Z]$.
Thus the invertible constituents of $F(Z)$ form the stabilizer $H$
of $Z$ under the action of $G(\C)$, each with multiplicity one.
If $H$ is nontrivial, Lemma~\ref{lem:restrict-class} applied to the
pointed subcategory shows that all constituents are invertible.
This proves the first case, which also includes $F(Z)=\one$.

Otherwise take a nonunit simple constituent $Y$ of least dimension.
Then $Y^+Z$ contains $Z$ and has strictly larger dimension, so
its endomorphism algebra has dimension at least two. By rigidity
and \eqref{eq:class-index},
\[
 \dim_\CC\Hom_\C(Y^*Y,F(Z))
      =\dim_\CC\End_{\cZ(\C)}(Y^+Z)\ge2 .
\]
The unit occurs once on both sides of the Hom space. Hence $Y^*Y$
and $F(Z)$ have a common nonunit constituent, of dimension at least
$d_Y$ by minimality. This gives $d_Y^2\ge1+d_Y$.
Two nonunit constituents of $F(Z)$, counting multiplicity, would now
give $d_Z\ge 2+\sqrt5>4$. Thus $F(Z)\simeq\one\oplus Y$.
Rigidity gives $[X^+Z:Z]=[(X^*)^+Z:Z]$ for every simple $X$.
By \eqref{eq:branching} this makes $F(Z)$ self-dual, hence $Y\simeq Y^*$.
The common nonunit constituent above can only be $Y$, as required.
\end{proof}

\subsection{Braided class sizes just above four}\label{sec:class-above-four}
The exclusion in Theorem~\ref{thm:ratios} concerns the Galois orbit
of the unit. For an arbitrary class, the internal end in
\eqref{eq:class-index} puts $d_Z$ in the index set $\mathcal I$ of
Section~\ref{sec:algebra-index}. Thus the classification
\cite[Theorem~1.1]{FI} gives a necessary condition on $d_Z$.

\begin{corollary}\label{cor:class-above-four}
Let $Z$ be a conjugacy class of a braided complex fusion category $\C$.
If $4<d_Z<5$, then $F(Z)\simeq\one\oplus Y$ for a self-dual simple
$Y\in\C_{\rm ad}$ with $[Y^2:Y]\ge1$. If $4<d_Z\le1+q_{14}$, then
\begin{equation}\label{eq:class}
 d_Z\in\left\{\frac{5+\sqrt{13}}2,\ \eta,\ \frac{5+\sqrt{17}}2,
              \ 3+\sqrt3,\ \frac{5+\sqrt{21}}2\right\},
\end{equation}
where $\eta$ is the largest root of $T^3-8T^2+17T-5$.
The same numerical restriction holds for the normalized
M\"uger coset masses $q_X$ of \eqref{eq:transparent-index} in this interval.
\end{corollary}
\begin{proof}
By \eqref{eq:class-index} of Theorem~\ref{thm:class-index},
$F(Z)$ is isomorphic as an object to the internal end of the simple
$Z$ for the action by the positive lift. This internal end is a
connected Frobenius algebra by the construction in \cite[\S3.1]{FI}.
Thus \cite[Proposition~3.3 and Theorem~1.1]{FI} give the asserted
decomposition and \eqref{eq:class}, respectively. By the branching
formula~\eqref{eq:branching}, $Y^+Z$ contains $Z$ and has strictly
larger dimension. As in Proposition~\ref{prop:small-shape},
\begin{equation}\label{eq:class-loop-above-four}
 1+[Y^2:Y]=\dim_{\CC}\Hom_\C(Y^*Y,F(Z))
          =\dim_{\CC}\End_{\cZ(\C)}(Y^+Z)\ge2 .
\end{equation}
Finally $q_X=d_{Z(X)}$ by Theorem~\ref{thm:class-index}.
\end{proof}

All five values in \eqref{eq:class} occur as connected Frobenius
algebra indices. Which of them occur as braided class sizes is a
separate question. For classes in the Galois orbit of the unit,
Theorem~\ref{thm:ratios} rules out all five in the braided case.

\section{Fusion rules below four}\label{sec:graph}

Let $\C$ be braided, let $Z$ be a class of size $q=d_Z=q_n<4$ and put
$\K=\langle F(Z)\rangle$. By Theorem~\ref{thm:class-index},
$\K\subseteq\C_{\rm ad}$. We prove Theorem~\ref{thm:graph} by
recovering multiplication by $F(Z)$ from a rooted graph. The position
of the root and the M\"uger center of $\K$ will both be important.

\subsection{The graph of a class}
Write $\M=\C^+Z$ and form the matrix
\[
    M_{X,W}=[X^+Z:W],\qquad X\in\Irr\C,\quad W\in\Irr\M .
\]
Take the bipartite graph with incidence matrix $M$, with even vertices
on the $\C$ side. Write $\Gamma$ for the connected component rooted
at $\one$. Its root is a leaf with neighbor $Z$.

\begin{lemma}\label{lem:class-graph}
The even vertices of $\Gamma$ are the simples of $\K$. The graph has
norm $\sqrt q$. Its positive eigenvector normalized at the root has
weights $d_X$ at even vertices and $d_W/\sqrt q$ at odd vertices,
all at least one.
\end{lemma}
\begin{proof}
The $(X,T)$ entry of $MM^{\mathsf t}$ counts the walks of length
two from $T$ to $X$, with edges counted with multiplicity.
Semisimplicity, rigidity and the identification of the internal end
in Theorem~\ref{thm:class-index} give
\begin{equation}\label{eq:graph-square}
\begin{aligned}
  (MM^{\mathsf t})_{X,T}
    &=\dim_{\CC}\Hom_{\cZ(\C)}(X^+Z,T^+Z)\\
    &=\dim_{\CC}\Hom_{\cZ(\C)}((T^*X)^+Z,Z)\\
    &=\dim_{\CC}\Hom_\C(T^*X,F(Z))=[TF(Z):X].
\end{aligned}
\end{equation}
Thus $MM^{\mathsf t}$ represents multiplication by $[F(Z)]$.
The walks of length $2j$ starting at $\one$ reach precisely the
constituents of $F(Z)^j$. Since $F(Z)$ is self-dual by
\eqref{eq:branching}, these constituents for $j\ge0$ exhaust
$\Irr\K$.

For the column vectors $d=(d_X)_X$ and $e=(d_W)_W$ we have
$Me=qd$ by taking dimensions of $X^+Z$, and $M^{\mathsf t}d=e$
by \eqref{eq:branching}. It follows that $(d,e/\sqrt q)$ is a
positive eigenvector for the adjacency matrix of the whole graph
with eigenvalue $\sqrt q$. Its restriction to $\Gamma$ gives the
Perron vector there, and $d_{\one}=1$.

The even weights are at least one. To see the same for the odd
weights, first note that
\[
 e^{\mathsf t}e=d^{\mathsf t}Me=q d^{\mathsf t}d=q\Delta .
\]
The vector $e$ is a dimension vector for the $\C$-action on $\M$,
since $\FP(X^+W)=d_Xd_W$. Hence the last equality identifies
$e/\sqrt q$ with the normalized dimension vector of $\M$.
By \eqref{eq:internal-dim}, the square of the weight at $W$ is
$\FP(\underline{\End}_\C(W))$, which is at least one since this
internal end contains the unit.
\end{proof}

A double edge would give norm at least two. Hence $\Gamma$ is
a simple connected graph of norm $2\cos(\pi/n)<2$, so it is a
finite Dynkin diagram of type $A,D,E$ with Coxeter number $n$
\cite[Theorem~1.1.2 and Proposition~1.1.3]{GPgraph}.
For the branched diagrams
the arm lengths, measured in edges, are as follows.
\[
\begin{array}{c|cccc}
    \Gamma&D_t\ (t\ge4)&E_6&E_7&E_8\\ \hline
    \text{arm lengths}&(1,1,t-3)&(1,2,2)&(1,2,3)&(1,2,4)\\
    n&2t-2&12&18&30
\end{array}
\]
The root must lie at the end of a longest arm. To see this, put
$\theta=\pi/n$ and write $a_0,\ldots,a_\ell$ for the weights along
an arm of length $\ell$ from its leaf to the branch vertex. The leaf
equation and the recurrence at vertices of degree two read
\[
 a_{-1}=0,\qquad a_{i+1}=2\cos(\theta)a_i-a_{i-1}
          \quad(0\le i<\ell).
\]
Hence $a_i=a_0\sin((i+1)\theta)/\sin\theta$. The branch weight is
common to all arms, and $\ell+1\le n/2$ in the table. Therefore the
longer the arm, the smaller the leaf weight. By Lemma~\ref{lem:class-graph}
the root has minimum weight.

For odd $n$ or $n=4$ the diagram is $A_{n-1}$. At $n=6$ the
possibilities are $A_5$ and $D_4$. For $D_4$ the three even vertices
are leaves of weight one, so $\K$ is pointed with group $C_3$.
Equation~\eqref{eq:branching} gives $F(Z)$ as the sum of its three
simples. We next exclude branching for even $n\ge8$.

\subsection{The M\"uger center at an even parameter}
We first record how a nondegenerate subcategory constrains a class
whose underlying object it contains. We will use this fact twice,
first to force degeneracy and later to count classes.

\begin{lemma}\label{lem:class-factor}
Let $\mathcal L\subseteq\C$ be a nondegenerate braided fusion
subcategory. Under the factorization $\C\simeq\mathcal L\bo\mathcal L'$,
the classes $Z$ with $F(Z)\in\mathcal L$ are parametrized by pairs
$(V,\chi)$ consisting of a simple object of $\mathcal L$ and a
half-braiding on the unit of $\mathcal L'$. The corresponding
underlying object is $VV^*\bo\one$ and $d_Z=d_V^2$.
\end{lemma}
\begin{proof}
Multiplication gives the braided factorization by
\cite[Theorem 3.13]{DGNO}. As in the proof of Corollary~\ref{cor:fib-count}, the center and the
forgetful functor factor over this product, and its classes are
pairs of classes of the factors.
For the underlying object to lie in $\mathcal L$, the second component
must be supported on the unit. The unit has multiplicity one by
Theorem~\ref{thm:class-index}, leaving exactly the choice of $\chi$.

Finally $\cZ(\mathcal L)\simeq\mathcal L\bo\mathcal L^{\rev}$
by \cite[Proposition 3.7]{DGNO}, where the second factor has the
reversed braiding. The forgetful functor takes $V\bo W$ to $VW$.
This contains the unit precisely for $W\simeq V^*$, as claimed.
\end{proof}

Suppose now that $n$ is even and $n\ge8$. The neighbor $Z$ of the root has
degree two, since every longest arm in a branched diagram in this
range has length at least two. By \eqref{eq:branching},
\[
         F(Z)=\one\oplus Y,\qquad Y\simeq Y^*\text{ simple},
         \qquad 2<d_Y=q-1<3 .
\]
In particular $\K$ cannot be symmetric, since symmetric fusion
categories are integral \cite[Theorem 2.43]{DGNO}.

\begin{lemma}\label{lem:class-center}
For even $n\ge8$ the M\"uger center of $\K$ is nontrivial.
\end{lemma}
\begin{proof}
The restriction of $MM^{\mathsf t}$ to the even vertices of $\Gamma$
is irreducible by connectedness. Its Perron vector normalized at
$\one$ is therefore the unique solution of a linear system over
$\QQ(q)$. By Lemma~\ref{lem:class-graph} this gives $d_V\in\QQ(q)$
for every $V\in\Irr\K$.

If $\K$ were nondegenerate, Lemma~\ref{lem:class-factor} with
$\mathcal L=\K$ would give $d_V^2=q$ for a simple $V$ of $\K$.
It would follow that $\sqrt q\in\QQ(q)$.
But for $\zeta=\exp(\pi i/n)$ the assignment
$\zeta\mapsto\zeta^{n+1}=-\zeta$ defines an automorphism of
$\QQ(\zeta)$, since $\gcd(n+1,2n)=1$ for even $n$.
It fixes $q$ and negates $\sqrt q=\zeta+\zeta^{-1}$, contradicting
$\sqrt q\in\QQ(q)$.
\end{proof}

\begin{proposition}\label{prop:class-path}
For even $n\ge8$ the diagram is $A_{n-1}$ and its two leaves are
precisely the simple objects of the M\"uger center of $\K$.
\end{proposition}
\begin{proof}
Since the edges are simple, the diagonal entry of $MM^{\mathsf t}$
at an even vertex $V$ is its degree. On the other hand
\eqref{eq:graph-square} gives this entry as $[VF(Z):V]=1+[VY:V]$.
By rigidity and the braiding we obtain
\begin{equation}\label{eq:class-degree}
                [VV^*:Y]=\deg_\Gamma(V)-1 .
\end{equation}
In particular each simple of the M\"uger center must be a leaf.
Otherwise its product with its dual would contain $Y$, forcing the
center to contain $\langle Y\rangle=\K$, contrary to nonsymmetry.

There is a nonunit simple in the center by
Lemma~\ref{lem:class-center}. All such simples have the same
dimension $a$. Indeed, a path has only one other leaf, and in $D_t$
the two short arms have equal leaf weights. In each exceptional
diagram a leaf is even precisely when the length of its arm has
the same parity as the longest arm, leaving just one even leaf
besides the root.

The symmetric center is integral, so $a$ is a positive integer.
For any nonunit simple $V$ in it, $VV^*$ contains the unit once
and all its remaining constituents lie in the center. Therefore
$a^2=1+ma$ for some integer $m\ge0$, which forces $a=1$.

Thus there must be a second even leaf of minimum weight. Among the
branched diagrams in this range only $E_6$ has two longest arms.
Its even vertices would be $\one,Y,g$, with $g$ invertible of
order two. As $Y$ is the only noninvertible simple, $gY\simeq Y$.
The branch vertex $Y$ has degree three, so
\eqref{eq:class-degree} and rigidity give
\[
                   Y^2\simeq\one\oplus g\oplus 2Y .
\]
These are the near-group rules of the $E_6$ even part, excluded
for braided categories in the proof of Theorem~\ref{thm:ratios}.
Thus only the path remains. Its two leaves are even, and the second
must be central by Lemma~\ref{lem:class-center}.
\end{proof}

\subsection{Fusion rules and the count for odd parameters}
In a path $A_{n-1}$ label the even vertices in order from the root
by $X_0=\one,X_1,\ldots,X_s$, where $s=\lfloor(n-2)/2\rfloor$.
For $n=3$ the ring is trivial. In the rest of the path calculation
assume $n\ge4$. The neighbors of $Z$ give
$F(Z)\simeq\one\oplus X_1$. The matrix of multiplication by $X_1$
is obtained by subtracting the identity from the block of
$MM^{\mathsf t}$ on $\Gamma$. Each even vertex has one walk of
length two to each adjacent even vertex in this ordering, and
one return walk for each incident edge. The final even vertex
is a leaf exactly when $n$ is even. Thus
\begin{equation}\label{eq:even-path}
\begin{aligned}
 X_1X_i&\simeq X_{i-1}\oplus X_i\oplus X_{i+1} &&(1\le i<s),\\
 X_1X_s&\simeq
   \begin{cases}
       X_{s-1}\oplus X_s &\text{if $n$ is odd},\\
       X_{s-1} &\text{if $n$ is even}.
   \end{cases}
\end{aligned}
\end{equation}
This recursion expresses each basis element as a polynomial in
$[X_1]$ and hence determines all products. In $\SU_{n-2}$, multiplication
by label $1$ has matrix the adjacency matrix of $A_{n-1}$, and
the square of label $1$ is the sum of labels $0$ and $2$
\cite[\S1]{EMguide}. Squaring the matrix and subtracting the identity
therefore gives precisely \eqref{eq:even-path} on even labels.
This proves that $[X_i]\mapsto [2i]$ identifies $K_0(\K)$ with $R_n$.
The normalized path weights give
\begin{equation}\label{eq:even-path-dims}
             d_{X_i}=\frac{\sin((2i+1)\pi/n)}{\sin(\pi/n)} .
\end{equation}

Suppose $n\ge5$ is odd. For every $i>0$ the coefficient of $X_i$
in $X_1X_i$ is one, so $X_iX_i^*$ contains $X_1$. Consequently
$\K_{\rm ad}=\K$ and every nonunit simple generates $\K$.
The number $d_{X_1}=q_n-1$ is nonintegral, since $2<q_5<3$
and $3<q_n<4$ for $n\ge7$. Thus $\K$ is not symmetric.
Its M\"uger center, being a proper fusion subcategory, must be
trivial. It follows that $\K$ splits off as a braided factor by
\cite[Theorem 3.13]{DGNO}. This argument uses only the fusion
rules and the existence of a braiding. In particular it applies
to every braided category with based ring $R_n$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:graph}]
For odd $n\ge5$ fix any fusion subcategory $\K$ of $\C$ with
based ring $R_n$. In $\K$ there is a unique simple of dimension
$2\cos(\pi/n)$, namely $X_s$. Indeed, in \eqref{eq:even-path-dims}
the only odd integer $2i+1$ giving the sine of $2\pi/n$ is $n-2$.
In $\cZ(\K)$ the diagonal class $X_s\bo X_s^*$ thus has size $q_n$,
and its underlying object generates $\K$.

By Lemma~\ref{lem:class-factor}, the classes of size $q_n$ with
$\langle F(Z)\rangle=\K$ are exactly the products of this diagonal
class with a half-braiding on the unit in $\K'$.

A half-braiding on the unit is a tensor automorphism of the identity,
hence a character of the universal grading group
\cite[Proposition 2.3(iii)]{DGNO}. Every such automorphism on $\K$
is trivial because $\K_{\rm ad}=\K$. Since a tensor automorphism
on $\K\bo\K'$ amounts to one on each factor, restriction to $\K'$
identifies the choices above with the half-braidings on the unit
of $\C$. The braiding makes $U(\C)$ abelian, so there are $|U(\C)|$
choices.

Distinct subcategories give disjoint sets of classes because
$\langle F(Z)\rangle$ recovers the subcategory. By the first part of
the proof every class of size $q_n$ arises in this way. Thus if $r_n$
counts the subcategories, we obtain
\begin{equation}\label{eq:odd-count}
        \#\{Z\in\Irr\cZ(\C):[I(\one):Z]>0,\ d_Z=q_n\}
                 = r_n\,|U(\C)| .
\end{equation}
This proves both the count and the converse for odd parameters.
At $n=5$ the formula agrees with \eqref{eq:fib-count}, since
every Fibonacci subcategory of a braided $\C$ is a tensor factor.
\end{proof}

\subsection{Invertible objects and the first three nontrivial sizes}
\begin{corollary}\label{cor:even}
For even $n\ge4$ a class of size $q_n$ forces an invertible object
of order two in $\C_{\rm ad}$, except in the pointed case at $n=6$,
where there is an invertible object of order three.
For all parameters with $1<q_n\le3$ we have the following conclusions.
\begin{enumerate}
\item If $d_Z=2$, then $F(Z)=\one\oplus g$ with $g$ of order two.
If $Z=Z(X)$ for a simple $X$ then $gX\simeq X$.
\item If $2<d_Z<3$, then $n=5$ and $\K$ is a nondegenerate braided
factor with Fibonacci fusion rules. Conversely such a factor gives
a M\"uger coset of mass $q_5$ after normalization.
\item If $d_Z=3$, then $\C_{\rm ad}$ contains a Tannakian subcategory
braided equivalent to $\Rep(C_3)$ or $\Rep(C_2)$. In the nonpointed
case $\K$ has the fusion rules of $\Rep(S_3)$.
\end{enumerate}
\end{corollary}
\begin{proof}
For even $n$ in the path case, \eqref{eq:even-path-dims} gives
$X_s$ as the sole nonunit invertible of $\K$. It has order two.
The $D_4$ case gives $C_3$, and $\K\subseteq\C_{\rm ad}$ in all cases.
At $n=4$ we have $g=X_1$. If $Z=Z(X)$ then $g$ occurs in $XX^*$
by Theorem~\ref{thm:class-index}, whence $gX\simeq X$ by rigidity.

The only $n$ with $2<q_n<3$ is $5$.
Equation~\eqref{eq:even-path} gives the Fibonacci rule, in agreement
with Theorem~\ref{thm:fib}. Conversely let $T$ be the nonunit simple
of such a factor. The only transparent summand of $TT^*$ is $\one$
since the factor is nondegenerate, so $q_T=d_T^2=q_5$.

Every invertible of $\C$ centralizes $\C_{\rm ad}$ by
\cite[Proposition 3.25]{DGNO}. Thus in the $D_4$ case the pointed
subcategory $\K$ is symmetric, hence Tannakian by its odd order
\cite[Theorem 2.43]{DGNO}. In the $A_5$ case put $Y=X_1$ and $g=X_2$.
The rules are
\[
           g^2\simeq\one,\qquad gY\simeq Y,\qquad
           Y^2\simeq\one\oplus g\oplus Y .
\]
Here $g$ centralizes $\K$. If it generated $\mathrm{sVec}$, it could
not fix $Y$ by \cite[Lemma 3.28]{DGNO}. Thus it generates $\Rep(C_2)$.
\end{proof}

\begin{example}\label{ex:class-three}
Both possibilities at size three occur in symmetric categories.
In $\Rep(G)$ the underlying object of the class indexed by a
conjugacy class of $G$ is its permutation module under conjugation
\cite[Example 5.5]{ENO}. For the transpositions in $S_3$ this is the
sum of $\one$ and the standard two-dimensional representation.
For the double transpositions in $A_4$ it is the regular
representation of the quotient $C_3$ inflated to $A_4$.
\end{example}

\begin{example}\label{ex:transparent-two}
An index-two M\"uger coset can come from a nontrivial stabilizer.
Take $C_3$-graded vector spaces with a linear involution sending
degree $a$ to $-a$, using the diagonal involution on tensor products.
For a primitive cube root $\omega$, use the braiding
$v_a\tens w_b\mapsto\omega^{ab}w_b\tens v_a$ on homogeneous vectors.
The bicharacter is invariant under simultaneous inversion, so these
maps intertwine the involutions and satisfy the hexagon identities.
Degree zero gives the simples $\one,g$ of $\Rep(C_2)$. The remaining
simple $X$ consists of two lines in degrees $1,-1$ interchanged by the
involution. The double braiding on the product of the two degree-one
lines in $X^2$ acts by $\omega^2$, so the M\"uger center is precisely
$\Rep(C_2)$. The degree-zero part of $X^2$ is the regular representation
of $C_2$ and the other two degrees give $X$. We have $gX\simeq X$
and $q_X=4/2=2$ for the singleton coset of $X$.
\end{example}

\section{Rank bounds}\label{sec:bounds}
Let $\C$ be a braided fusion category with M\"uger center $\E$.
Two ranks arise from the coset descriptions of
Section~\ref{sec:classes}. The rank of the normalized matrix
$\widetilde S$ of \cite[(32)]{DGNO}, with both indices ranging over
$\Irr\C$, counts the $\E$-cosets \cite[Theorem 3.4]{DGNO}. The rank
of $\C$ counts the conjugacy classes by \eqref{eq:class-sums}
and Theorem~\ref{thm:class-index}. Put $u=|U(\C)|$ and recall
that $r_n$ counts the fusion subcategories with based ring $R_n$
for odd $n\ge5$.

\begin{corollary}\label{cor:ranks}
For $b=2$ one has
\begin{align}
 b\operatorname{rank}(\widetilde S)\,\FP(\E)
     &\le \Delta+(b-1)\FP((\C_{\rm ad})'),\label{eq:rank-S}\\
 b\operatorname{rank}(\C)
     &\le \Delta+(b-1)u .\label{eq:rank-C}
\end{align}
If $\gcd(|G(\C_{\rm ad})|,6)=1$, then
\begin{equation}\label{eq:odd-correction}
   4\operatorname{rank}(\C)
        \le\Delta+3u+u\sum_{\substack{n\ge5\\ n\text{ odd}}}(4-q_n)r_n .
\end{equation}
Under the same coprimality hypothesis, both \eqref{eq:rank-S} and
\eqref{eq:rank-C} hold with $b=4$ whenever all $r_n$ vanish.
In particular this holds if $\C$ is weakly integral and satisfies
the coprimality hypothesis.
\end{corollary}
\begin{proof}
For a list of $r$ positive numbers of sum $s$, suppose $a$ entries
are one and the others are at least $b$. Then $s\ge a+b(r-a)$,
or equivalently
\[
                         br\le s+(b-1)a.
\]
Apply this first to the indices of the $\E$-cosets, with $b=2$.
Their sum is $\Delta/\FP(\E)$ since they partition the simple
objects of $\C$. By \eqref{eq:one-coset}, the union of the cosets
of index one has simple objects exactly those of $(\C_{\rm ad})'$.
Each such coset has mass $\FP(\E)$, so their number is
$\FP((\C_{\rm ad})')/\FP(\E)$. Multiplying the bound by $\FP(\E)$
proves \eqref{eq:rank-S}.

For the class sizes the sum is $\Delta$ by \eqref{eq:class-sums}.
Applying Proposition~\ref{prop:galois-matrix} with $\sigma=\id$
counts the classes of size one. There are $u$ since $U(\C)$ is
abelian. All other sizes are at least two, giving \eqref{eq:rank-C}.

Suppose now that $\gcd(|G(\C_{\rm ad})|,6)=1$. By
Corollary~\ref{cor:even} no class size below four has an even
parameter. Hence
\[
 4\operatorname{rank}(\C)-\Delta
   =\sum_Z(4-d_Z)
   \le 3u+\sum_{\substack{n\ge5\\ n\text{ odd}}}
               (4-q_n)\,\#\{Z:d_Z=q_n\}.
\]
Only finitely many terms are nonzero since the $q_n$ are distinct.
Using \eqref{eq:odd-count} proves \eqref{eq:odd-correction}.
If all $r_n$ vanish, every class of size greater than one has size
at least four. This applies also to every $q_X>1$ by
Theorem~\ref{thm:class-index}, so both counts work with $b=4$.
Finally, if $\C$ is weakly integral, each $F(Z)\in\C_{\rm ad}$
has integral dimension by \cite[Proposition 8.27]{ENO}. Thus the
nonintegral values $q_n$ for odd $n\ge5$ cannot occur, forcing
$r_n=0$ by \eqref{eq:odd-count}.
\end{proof}

The M\"uger center alone does not restrict the list of possible sizes
below four. Indeed, given any symmetric fusion category $\E$ and
$n\ge3$, the product $\SU_{n-2}\bo\E$ has M\"uger center $\E$.
For the fundamental simple tensored with the unit, the transparent
part of the product with its dual is the unit. Hence its $\E$-coset
has index $q_n$ by \eqref{eq:transparent-index}.

\section{An application of Frobenius divisibility}\label{sec:application}
Let $\C$ again be an arbitrary complex fusion category, with fusion
subcategories $\D,\E$. We recover the component and double-coset
formulas of \cite[(10.6) and Corollary~10.7]{BPS}. Only this section
uses the module divisibility theorem of that paper.

\begin{corollary}\label{cor:bilocal}
Let $\N$ be an indecomposable finite semisimple left $\C$-module
category. Let $\mathcal P$ be an indecomposable component of its
restriction to $\E$ and $K$ a simple object of $\mathcal P$. Then
\begin{equation}\label{eq:component-div}
 \dim(\E)\,\frac{\sum_{L\in\Irr\mathcal P}|L|^2_\N}{|K|^2_\N}
       =\frac{\dim(\E)^2}{|K|^2_{\mathcal P}}\in\OO .
\end{equation}
In particular, if $\B=\D X\E$ is a double coset in $\C$, then
for every simple $K\in\B$,
\[
            \frac{\dim(\D)\dim(\E)\,\mu(\B)}{|K|^2}\in\OO .
\]
\end{corollary}
\begin{proof}
By \eqref{eq:component-norms}, passing from $\mathcal P$ to $\N$
multiplies each squared norm by the same nonzero factor
$c_{\mathcal P}$. This cancels in the ratio of the sum to the term
at $K$. The sum of the squared norms computed in $\mathcal P$ is
$\dim(\E)$ by \eqref{eq:blocksum}, proving the equality.
The right side is an algebraic integer by \cite[Theorem 1.2]{BPS}
applied to the indecomposable $\E$-module category $\mathcal P$.

For the double coset, use the action of $\C\bo\C^{\op}$ on $\C$
and restrict to $\D\bo\E^{\op}$ as in Proposition~\ref{prop:intersection}.
By \eqref{eq:two-actions} the left side of \eqref{eq:component-div}
becomes
\[
    \dim(\D)\dim(\E)\,
    \frac{\dim(\C)\sum_{L\in\Irr\B}|L|^2}{\dim(\C)|K|^2}.
\]
Cancellation gives the second assertion.
\end{proof}

Taking $\E=\C$ in \eqref{eq:component-div} recovers the categorical
module assertion of \cite[Theorem 1.2]{BPS}. Taking $\D=\C$ and
$\E=\Vect$ in the double-coset assertion gives
$\dim(\C)^2/|K|^2\in\OO$ for every simple $K$.

\begin{samepage}
\section*{Acknowledgments}
We thank Ce Shen for the extension of the block dimension identity
to restricted supports (Lemma~\ref{lem:mass-support}), which arose
from his work on the Lean formalization of \cite{BPS}.

Sebastian Burciu was supported by a grant of the Ministry of Research,
Innovation and Digitization, CNCS--UEFISCDI, project number
PN-IV-P1-PCE-2023-0264, within PNCDI~IV.
S\'ebastien Palcoux is supported by the National Natural Science
Foundation of China (NSFC) under Grant No.~12471031.

\end{samepage}


\begin{thebibliography}{99}\footnotesize\raggedright\setlength{\itemsep}{0pt}
\bibitem{AMP} N. Afzaly, K. Morrison and D. Penneys,
\emph{The classification of subfactors with index at most $5\frac14$},
Mem. Amer. Math. Soc. \textbf{284} (2023), no.~1405. \arxiv{1509.00038}.

\bibitem{BDKM} J. Bajpai, S. Das, K. S. Kedlaya and J. Mello,
\emph{On the classification of small cyclotomic integers},
\arxiv{2609.05853}.

\bibitem{BCEGP} M. Bischoff, I. Charlesworth, S. Evington, L. Giorgetti
and D. Penneys, \emph{Distortion for multifactor bimodules and
representations of multifusion categories}, Doc. Math. \textbf{30} (2025), 497--586. \arxiv{2010.01067}.

\bibitem{BB} A. Brugui\`eres and S. Burciu,
\emph{On normal tensor functors and coset decompositions for fusion categories},
Appl. Categ. Structures \textbf{23} (2015), 591--608.
\arxiv{1210.3922}.

\bibitem{BurGal} S. Burciu,
\emph{On the Galois symmetries for the character table of an integral fusion category},
J. Algebra Appl. \textbf{22} (2023), no.~1, 2350026. \arxiv{2005.13944}.

\bibitem{BurPrem} S. Burciu,
\emph{On some Frobenius type divisibility results in a premodular category},
\arxiv{2209.12530}.

\bibitem{BurIM} S. Burciu, \emph{An It\^o--Michler type theorem and the prime class graph
of weakly integral braided fusion categories}, \arxiv{2611.04942}.

\bibitem{FI} S. Burciu and S. Palcoux,
\emph{Indices of Frobenius subalgebras in tensor categories},
\href{https://hexagonmath.org/2612.05817v1}{Hexagon~2612.05817v1}, 2026.

\bibitem{BPS} S. Burciu, S. Palcoux and C. Shen,
\emph{Frobenius divisibility for fusion categories and their module categories},
\href{https://hexagonmath.org/2612.01644v3}{Hexagon 2612.01644v3}, 2026.

\bibitem{CFHPS} Q. Chen, G. Ferrer, B. Hungar, D. Penneys and S. Sanford,
\emph{Manifestly unitary higher Hilbert spaces}, J. Lond. Math. Soc. (2) \textbf{113} (2026), no.~5, e70532. \arxiv{2410.05120}.

\bibitem{CHJP} Q. Chen, R. Hern\'andez Palomares, C. Jones and D. Penneys,
\emph{$Q$-system completion for $C^*$ $2$-categories},
J. Funct. Anal. \textbf{283} (2022), no. 3, 109524.
\arxiv{2105.12010}.

\bibitem{CSZ} K. Coulembier, M. Stroi\'nski and T. Zorman,
\emph{Simple algebras and exact module categories}, \arxiv{2501.06629}.

\bibitem{DGNO} V. Drinfeld, S. Gelaki, D. Nikshych and V. Ostrik,
\emph{On braided fusion categories I},
Selecta Math. (N.S.) \textbf{16} (2010), 1--119.
\arxiv{0906.0620}.

\bibitem{DMNO} A. Davydov, M. M\"uger, D. Nikshych and V. Ostrik,
\emph{The Witt group of non-degenerate braided fusion categories},
J. Reine Angew. Math. \textbf{677} (2013), 135--177.
\arxiv{1009.2117}.

\bibitem{EMphi} C. Edie-Michell,
\emph{A complete classification of unitary fusion categories tensor generated
by an object of dimension $(1+\sqrt{5})/2$},
Int. Math. Res. Not. IMRN \textbf{2022}, no.~2, 801--845. \arxiv{1904.08909}.

\bibitem{EMguide} C. Edie-Michell and S. Morrison,
\emph{A field guide to categories with $A_n$ fusion rules},
\arxiv{1710.07362}.

\bibitem{EGNO} P. Etingof, S. Gelaki, D. Nikshych and V. Ostrik,
\emph{Tensor categories}, Math. Surveys Monogr. \textbf{205},
Amer. Math. Soc., Providence, RI, 2015.

\bibitem{ENO} P. Etingof, D. Nikshych and V. Ostrik,
\emph{On fusion categories},
Ann. of Math. (2) \textbf{162} (2005), 581--642.
\arxiv{math/0203060}.

\bibitem{ENOh} P. Etingof, D. Nikshych and V. Ostrik,
\emph{Fusion categories and homotopy theory}, with an appendix by E. Meir,
Quantum Topol. \textbf{1} (2010), 209--273.
\arxiv{0909.3140}.

\bibitem{ENOTwisted} P. Etingof, D. Nikshych and V. Ostrik,
\emph{Twisted Deligne products of semisimple tensor categories},
\arxiv{2607.19560}.
\bibitem{WGT} P. Etingof, D. Nikshych and V. Ostrik,
\emph{Weakly group-theoretical and solvable fusion categories},
Adv. Math. \textbf{226} (2011), 176--205.
\arxiv{0809.3031}.

\bibitem{EGnear} D. E. Evans and T. Gannon,
\emph{Near-group fusion categories and their doubles},
Adv. Math. \textbf{255} (2014), 586--640. \arxiv{1208.1500}.

\bibitem{GPgraph} P. Galashin and P. Pylyavskyy,
\emph{Quivers with subadditive labelings: classification and integrability},
Math. Z. \textbf{295} (2020), 945--992. \arxiv{1606.04878}.

\bibitem{GNN} S. Gelaki, D. Naidu and D. Nikshych,
\emph{Centers of graded fusion categories}, Algebra Number Theory \textbf{3} (2009), no.~8, 959--990. \arxiv{0905.3117}.

\bibitem{GP} M. Ghosh and S. Palcoux,
\emph{Riemann hypothesis in tensor categories: A fixed-field Robin bound
for fusion categories}, \href{https://hexagonmath.org/2612.00332v3}{Hexagon 2612.00332v3}, 2026.

\bibitem{GJS} P. Grossman, D. Jordan and N. Snyder,
\emph{Cyclic extensions of fusion categories via the Brauer--Picard groupoid},
Quantum Topol. \textbf{6} (2015), no.~2, 313--331.
\href{https://doi.org/10.4171/QT/64}{doi:10.4171/QT/64}.

\bibitem{Jones} V. F. R. Jones, \emph{Index for subfactors},
Invent. Math. \textbf{72} (1983), 1--25.

\bibitem{LZ} Z. Liu and S. Zhu, \emph{Centers of braided tensor categories},
J. Algebra \textbf{614} (2023), 115--153. \arxiv{2108.09102}.

\bibitem{Longo} R. Longo, \emph{A duality for Hopf algebras and for
subfactors. I}, Comm. Math. Phys. \textbf{159} (1994), 133--150.

\bibitem{LR} R. Longo and J. E. Roberts, \emph{A theory of dimension},
K-Theory \textbf{11} (1997), 103--159. \arxiv{funct-an/9604008}.

\bibitem{MM} E. Meir and E. Musicantov,
\emph{Module categories over graded fusion categories},
J. Pure Appl. Algebra \textbf{216} (2012), 2449--2466.
\arxiv{1010.4333}.

\bibitem{O} V. Ostrik, \emph{On formal codegrees of fusion categories},
Math. Res. Lett. \textbf{16} (2009), 895--901.
\arxiv{0810.3242}.

\bibitem{OstrikRank3} V. Ostrik, \emph{Pivotal fusion categories of rank 3},
Mosc. Math. J. \textbf{15} (2015), no.~2, 373--396. \arxiv{1309.4822}.

\bibitem{Rowell} E. C. Rowell,
\emph{From quantum groups to unitary modular tensor categories},
Contemp. Math. \textbf{413} (2006), 215--230. \arxiv{math/0503226}.
\bibitem{Shimizu} K. Shimizu,
\emph{The pivotal cover and Frobenius--Schur indicators},
J. Algebra \textbf{428} (2015), 357--402. \arxiv{1309.4539}.

\bibitem{ShChar} K. Shimizu,
\emph{The monoidal center and the character algebra},
J. Pure Appl. Algebra \textbf{221} (2017), 2338--2371.
\arxiv{1504.01178}.
\bibitem{Thornton} J. Thornton,
\emph{On braided near-group categories}, \arxiv{1102.4640}.

\bibitem{Wa} L. C. Washington, \emph{Introduction to Cyclotomic Fields},
second ed., Grad. Texts in Math. \textbf{83}, Springer, New York, 1997.

\bibitem{Yu} Z. Yu,
\emph{Pre-modular fusion categories of small global dimensions},
Algebr. Represent. Theory \textbf{25} (2022), 521--538.
\arxiv{2001.00785}.
\end{thebibliography}
\end{document}